\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\definecolor{linkblue}{RGB}{0,0,114}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksdepth=2]{hyperref}
\hypersetup{pdfauthor={Yexu Xing},
 pdftitle={Chern character numbers of Hilbert schemes of points and generalized Kummer varieties}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\trp}{\mathsf T}
\newcommand{\dd}{\mathrm d}
\newcommand{\Z}{\mathcal Z}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\ee}{\mathrm e}
\newcommand{\hh}{\hbar}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\cB}{\mathcal B}
\newcommand{\cH}{\mathcal H}
\newcommand{\E}{\mathbb E}

\title{Chern character numbers of Hilbert schemes\\of points and generalized Kummer
varieties}
\author{Yexu Xing}
\date{}

\begin{document}

\makeatletter
{\centering{\LARGE\@title\par}\medskip{\large\@author\par}}
\makeatother
\smallskip
\begin{abstract}
We compute generating series for all tangent Chern character numbers of Hilbert
schemes of points on a K3 surface and of generalized Kummer varieties. A formal heat
equation for quadratic insertions in the stationary theory of the projective line
gives proofs of Oberdieck's Conjecture A and the Cholesky formula of Wang and Zhou
for pairs of odd characters. In rational complex cobordism, we find infinitely many
negative coefficients in the expansion of the Hilbert schemes in the Kummer product
basis, answering a question of Oberdieck, Song and Voisin. The first negative
coefficients occur in complex dimension 24. For both series and the two O'Grady
types, we prove the sign predicted by Beckmann and Song for the Fujiki constants of
products of even Chern characters. For products of even Chern classes we reduce
positivity on the two series to top degree. We prove positivity in complex
codimension at most 30 and in sufficiently high dimension for each fixed product. We
evaluate the Rozansky--Witten invariants of necklace graphs and verify Sawon's sign
conjecture for all these deformation types.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}
The Hilbert scheme of points on a K3 surface carries a holomorphic symplectic form.
Its tangent bundle is therefore self-dual, so its odd Chern characters vanish. On a
general surface, pairs of odd characters can contribute to the characteristic numbers
of the Hilbert scheme. We relate the two calculations by varying the tangent weights
at the origin of the affine plane.

When the weights are opposite, the tangent weights on the Hilbert scheme also occur
in opposite pairs. As the sum of the two surface weights varies, the first variation
of each odd character is half the preceding even character. The K3 series and the
integral of a pair of odd characters thus come from two coefficients of the same
local logarithm. We compute both coefficients using stationary Gromov--Witten
invariants of the projective line. The genus-zero term determines both the odd pair
and the full Kummer series. The K3 series requires both genus zero and genus one.

\subsection{Conventions and the K3 formula}
We work over~$\CC$ and use rational cohomology. Unless otherwise stated, a
surface~$S$ is smooth, connected and projective. For~$n\ge1$ let~$S^{[n]}=\Hilb^n(S)$
be the Hilbert scheme of points with
\begin{equation*}
S^{[n]}(\CC)=\{Z\subset S:\dim Z=0,\ \dim_\CC H^0(Z,\mathcal O_Z)=n\}\,,
\end{equation*}
where~$Z$ runs over closed subschemes. This Hilbert scheme is smooth of
dimension~$2n$ by Fogarty's theorem~\cite[p.~1]{EGL}. We put~$S^{[0]}=\mathrm{pt}$
and write~$TS^{[n]}=T(S^{[n]})$.

For a complex vector bundle~$E$ of rank~$r$ on~$X$ we use formal Chern
roots~$\alpha_1,\ldots,\alpha_r$ and the conventions
\begin{equation*}
c(E)=\prod_{\nu=1}^r(1+\alpha_\nu),\qquad
\ch_j(E)=\frac1{j!}\sum_{\nu=1}^r \alpha_\nu^j\in H^{2j}(X,\Q)\quad(j\ge0)\,.
\end{equation*}
In particular~$\ch_0(E)=r$. On a compact complex manifold of dimension~$m$,
$\int_X\alpha$ denotes evaluation of the component of degree~$2m$ on~$[X]$. We
put~$K_S=\bigwedge^2 T^*S$ and write
\begin{equation*}
K_S^2=\int_S c_1(K_S)^2=\int_S c_1(TS)^2,\qquad e(S)=\int_S c_2(TS)\,.
\end{equation*}

All generating series are formal. Brackets~$[M]$ extract the coefficient of a
monomial~$M$ in the indicated variables. Monomials have finite support, empty
products are one, and~$a!^2$ means~$(a!)^2$. For independent variables~$Q$
and~$t=(t_k)_{k\ge1}$ set
\begin{equation}\label{e:Z}
\Z_S(Q;t)=\sum_{n\ge0}Q^n\int_{S^{[n]}}\exp\left(\sum_{k\ge1}t_k\ch_{2k}(TS^{[n]})\right)\,.
\end{equation}
For finitely supported nonnegative integers~$d_k$, the coefficient
of~$Q^n\prod_{k\ge1} t_k^{d_k}$ vanishes unless~$\sum_{k\ge1} k d_k=n$.
Multiplication by~$\prod_{k\ge1} d_k!$ recovers the corresponding product integral.
Our~$t_k$ is Oberdieck's~$t_{2k}$.

A complex K3 surface is a compact connected complex surface~$S$
with~$K_S\simeq\mathcal O_S$ and~$H^1(S,\mathcal O_S)=0$~\cite[Chapter 1, Definition
3.1]{Huy}. For a nonprojective K3 surface~$S$, let~$S^{[n]}$ denote the Douady space
of zero-dimensional analytic subspaces~$Z\subset S$ with~$\dim_\CC H^0(Z,\mathcal
O_Z)=n$. The spaces~$S^{[n]}$ for~$n\ge1$ are holomorphic symplectic~\cite[\S6,
Proposition 5]{Beauville}, so their tangent bundles are self-dual and all odd
characters vanish. Thus~\eqref{e:Z} contains all the tangent character numbers in
this case.

We write the two series of Oberdieck~\cite[p.~1]{O} so that the end factors in the
first sum are explicit. For these series let~$q$ be a formal variable and
set~$t_0=0$. For~$r\ge1$ let~$k_i,\ell_i\ge0$ be integers for~$1\le i\le r$,
collected in vectors~$\mathbf k,\boldsymbol\ell$, with cyclic
conventions~$\ell_0=\ell_r$ and~$k_{r+1}=k_1$. Put
\begin{equation*}
w_i=\frac{q^{k_i+\ell_i}}{k_i!^2\ell_i!^2},\qquad
Y=\prod_{i=1}^r t_{k_i+\ell_{i-1}},\qquad
P=\prod_{i=1}^r k_i,\qquad R=\prod_{i=1}^r\ell_i\,.
\end{equation*}
In the first inner sum below require~$k_i,\ell_i\ge1$ for~$i<r$ and omit the all-zero
tuple. In the second require~$k_i+\ell_i>0$ for each~$i$.
\begin{align}
\cL(q)&=\sum_{r\ge1}(-1)^r2^{r-1}\sum_{\mathbf k,\boldsymbol\ell}
Y w_r\prod_{i=1}^{r-1}\frac{k_i\ell_i w_i}{k_i+\ell_i}\,,\label{e:L}\\
\cM(q)&=\sum_{r\ge1}\frac{2^{r-1}}r\sum_{\mathbf k,\boldsymbol\ell}
Y R\big(R+(-1)^rP\big)\prod_{i=1}^r\frac{w_i}{k_i+\ell_i}\,.\label{e:M}
\end{align}
Allowing~$\ell_i=0$ in~\eqref{e:M} only adds zero terms. In~\eqref{e:L} the
first~$r-1$ pairs contribute at least~$2(r-1)$ to the exponent of~$q$ when~$r>1$.
In~\eqref{e:M} each pair contributes at least one. Thus each nonzero summand
has~$q$-degree at least~$r$, also for~$r=1$. Both series belong
to~$q\Q[t_1,t_2,\ldots][[q]]$.

\begin{theorem}[Oberdieck's Conjecture A]\label{th:O}
For every complex K3 surface~$S$, let~$q=-Q+O(Q^2)$ be the unique series
in~$\Q[t_1,t_2,\ldots][[Q]]$ satisfying~$Q=-q\exp(2\cL(q))$. Then
\begin{equation}\label{e:O}
\Z_S(Q;t)=-\frac{Q^2}{q^2}\frac{\dd q}{\dd Q}\exp\big(24\cM(q)\big)\,.
\end{equation}
\end{theorem}
The linear coefficient of the change of variable is~$-1$, so its inverse exists.
Section~\ref{sec:O} proves the formula. Oberdieck checked it
through~$n=10$~\cite[p.~1]{O}. Wang and Zhou reproduce it as a conjecture
in~\cite[\S5.2, (74)]{WZ}.

\newpage
\subsection{Signs of character numbers}
An irreducible holomorphic symplectic manifold is a simply connected compact K\"ahler
manifold~$X$ with~$H^0(X,\Omega_X^2)=\CC\sigma$ for a nowhere degenerate
two-form~$\sigma$. For such~$X$ of dimension~$2n$, Oberdieck, Song and
Voisin~\cite[Question 5.9]{OSV} ask whether for every partition~$n=k_1+\cdots+k_r$
with positive parts,
\begin{equation}\label{e:sign}
(-1)^n\int_X \prod_{i=1}^r\ch_{2k_i}(TX)>0\,.
\end{equation}
Deformation equivalence is the equivalence relation generated by pairs of fibers of a
smooth proper family over a connected base. A manifold~$X$ has K3$^{[n]}$ type if it
is deformation equivalent to~$S^{[n]}$ for some K3 surface~$S$. Write~$z=-Q$. We
obtain strict positivity even after passing to the logarithm of~\eqref{e:Z}.

\begin{theorem}\label{th:pos}
Let~$S$ be a K3 surface, or a smooth projective complex surface with~$\int_S
c_1(TS)^2=0$ and~$\int_S c_2(TS)>0$. For every~$n\ge1$ and all nonnegative
integers~$d_k$ with~$\sum_{k\ge1}k d_k=n$ one has
\begin{equation}\label{e:logpos}
\left[z^n\prod_{k\ge1}t_k^{d_k}\right]\log\Z_S(-z;t)>0\,.
\end{equation}
Consequently~\eqref{e:sign} holds for every manifold of K3$^{[n]}$ type.
\end{theorem}
The proof in Section~\ref{sec:pos} uses two different expressions for the same
one-point functions. One shows that the first derivatives have nonnegative
coefficients. The other gives an upper bound. Together they control the negative term
in the genus-one formula. The condition~$K_S^2=0$ removes one of the two surface
invariants in the logarithm, leaving a series proportional to~$e(S)$
by~\eqref{e:globalK}.

Oberdieck, Song and Voisin prove the single-part case for~$S^{[n]}$ with~$S$ a K3
surface and all partitions for generalized Kummer varieties~\cite[Theorem 4.1 and
Proposition 4.7]{OSV}. Their decompositions~\cite[(15)]{OSV} also
imply~\eqref{e:sign} for K3$^{[n]}$ type through~$n=5$ by the product argument of
Section~\ref{sec:pos}. There we treat the two exceptional examples of O'Grady using
known computations. We leave the question for arbitrary deformation types open. We
return to products of ordinary Chern classes in Theorem~\ref{th:fuj}.

\subsection{Two odd characters}
On a surface Hilbert scheme, a single odd character has odd complex codimension and
integrates to zero. The first nontrivial case thus involves a pair. Wang and
Zhou~\cite[Theorem 1.4]{WZ} define~$B_{ij}$ for~$i,j\ge1$ by
\begin{equation}\label{e:oddgoal}
\int_{S^{[i+j-1]}}\ch_{2i-1}(TS^{[i+j-1]})\ch_{2j-1}(TS^{[i+j-1]})
=K_S^2 B_{ij}\,.
\end{equation}
They prove that these entries determine the logarithm with only odd characters. We
follow the normalization of their theorem and Conjecture~2~\cite[p.~36]{WZ}.
Indeed~$S^{[1]}=S$ forces~$B_{11}=1$ on taking~$S=\PP^2$. The additional factor of
two in the denominator of the last expression for~$B_{ij}$ in their
proof~\cite[p.~35]{WZ} would give~$B_{11}=1/2$.

We write vectors as columns and denote transposition by a superscript~$\trp$. The
Cholesky factor of a real positive definite matrix~$B$ is the lower triangular
matrix~$L$ with positive diagonal satisfying~$B=LL^\trp$.
\begin{theorem}[Wang--Zhou, Conjecture 2]\label{th:wz}
For each integer~$i\ge1$ define the polynomial
\begin{equation}\label{e:poly}
f_i(x)=\sum_{a=0}^{i-1}\frac{x^a}{a!^2(i-1-a)!^2}\,.
\end{equation}
The universal numbers in~\eqref{e:oddgoal} satisfy~$B_{ij}=(-1)^{i+j}\int_0^1
f_i(x)f_j(x)\,\dd x$. For every integer~$m\ge1$, the matrix~$B=(B_{ij})_{1\le i,j\le
m}$ is positive definite with~$B=LL^\trp$, where
\begin{equation}\label{e:chol}
L_{ij}=\begin{cases}
\displaystyle\frac{(-1)^{i+j}\sqrt{2j-1}}{(2i-1)!}\binom{2i-1}{i-j}^{\!2}&1\le j\le
i\le m\,,\\[4pt]
0&1\le i<j\le m\,.
\end{cases}
\end{equation}
\end{theorem}
Section~\ref{sec:odd} identifies the two-point integral with a polynomial inner
product and computes the projections by integration by parts. The positivity here
concerns the universal matrix. The multiplier~$K_S^2$ can vanish or be negative.
Corollary~\ref{c:kum} gives a second expression for~$B_{ij}$ as a scaled integral of
two even characters on a generalized Kummer variety.

\subsection{The generating series for generalized Kummer varieties}
The same change of variable also computes all tangent Chern character numbers of
generalized Kummer varieties. For an abelian surface~$A$ with origin~$0_A$
and~$n\ge1$, let
\begin{equation*}
\sigma_n\colon A^{[n]}\longrightarrow A,\qquad
Z\longmapsto\sum_{x\in\operatorname{Supp}Z}
\operatorname{length}(\mathcal O_{Z,x})\,x,\qquad
Y_n=\operatorname{Kum}_{n-1}(A)=\sigma_n^{-1}(0_A)\,.
\end{equation*}
The fiber~$Y_n$ is holomorphic symplectic of dimension~$2(n-1)$, with~$Y_1$ a
point~\cite[Definition 1 and Proposition 1]{Nie}. Its odd tangent characters vanish
by self-duality and~$\ch_0(TY_n)=2n-2$. It therefore suffices to keep the positive
even indices.

For an independent variable~$q$, define~$g_0(q;t)=1$ and, for~$a\ge1$, set
\begin{equation}\label{e:grec}
g_a(q;t)=\frac{q^a}{a!^2}
-2\sum_{b\ge1,\ c\ge0}
\frac{ab}{a+b}\frac{q^{a+b}}{a!^2 b!^2}\,t_{b+c}\,g_c(q;t)\,.
\end{equation}
These equations determine unique series~$g_a\in q^a\Q[t_1,t_2,\ldots][[q]]$. Indeed,
in degree~$d$ only terms with~$a+b+c\le d$ occur, and they use coefficients of~$g_c$
of degree strictly less than~$d$. Let~$q=q(z)$ be the inverse of~$z=q\exp(2\cL(q))$,
as in Theorem~\ref{th:O} with~$Q=-z$. Put~$G_1(z;t)=g_1(q(z);t)$ and
write~$D_z=z\partial_z$, $D_q=q\partial_q$, with the parameters~$t$ held fixed.

\begin{cor}[Kummer generating series]\label{c:kumseries}
For every abelian surface~$A$ we have
\begin{equation}\label{e:kumseries}
\boxed{\displaystyle
\sum_{n\ge1}(-1)^{n-1}z^n\int_{Y_n}
\exp\left(\sum_{a\ge1}t_a\ch_{2a}(TY_n)\right)
=D_z^3 G_1(z;t)}\,.
\end{equation}
Equivalently, for every~$n\ge1$,
\begin{equation}\label{e:kumlag}
(-1)^{n-1}\int_{Y_n}\exp\left(\sum_{a\ge1}t_a\ch_{2a}(TY_n)\right)
=n^2[q^n]\left(\exp(-2n\cL(q))\,D_q g_1(q;t)\right)\,.
\end{equation}
\end{cor}
The sign is determined by half the dimension of the fiber. For~$\sum_a a d_a=n-1$,
multiplying the coefficient of~$\prod_a t_a^{d_a}$ in~\eqref{e:kumlag}
by~$(-1)^{n-1}\prod_a d_a!$ recovers the product integral. The right side uses only
the finite sums needed through degree~$n$.

Nieper-Wi{\ss}kirchen expressed the genus of~$Y_n$ in terms of Hilbert schemes of a
test surface~\cite[Theorem 1]{Nie}. In Section~\ref{sec:kum} we evaluate the
resulting derivative of the Hilbert scheme logarithm. Only genus zero enters this
computation. The series~$G_1$ above is the component with index one of the vector
in~\eqref{e:fixed} at~$t_0=0$.

\subsection{The two cobordism bases}
In the applications we use the half-dimension as subscript in the notation
\begin{equation*}
 H_n=S^{[n]},\qquad K_n=Y_{n+1}=\operatorname{Kum}_n(A),\qquad
 H_0=K_0=\mathrm{pt}\,,
\end{equation*}
where~$S$ is a K3 surface and~$A$ an abelian surface. For an unordered
partition~$\lambda$ of~$n$, let~$K_\lambda=\prod_{r=1}^{\ell(\lambda)}
K_{\lambda_r}$, with~$\ell(\lambda)$ the number of parts. Write~$[X]$ for the class
of~$X$ in the rational complex cobordism ring, with multiplication given by Cartesian
product. By Oberdieck, Song and Voisin~\cite[Theorem 1.1(b)]{OSV} there is a unique
expansion
\begin{equation}\label{e:basis}
 [H_n]=\sum_{\lambda\vdash n}\beta_\lambda[K_\lambda]\,.
\end{equation}
The coefficients are positive in the examples through~$n=5$ in~\cite[(15)]{OSV}.
Question~5.12 there asks whether this holds in general. Comparing the two generating
series gives a negative answer already among partitions of length two.

\begin{theorem}\label{th:pair}
Let~$i,j\ge1$, $n=i+j$, $p=ij$, and let~$\delta_{ij}$ be the Kronecker delta. Then
\begin{equation}\label{e:pair}
 (1+\delta_{ij})\beta_{(i,j)}
 =\frac{12p^2-2n(n+4)p+4n^3+2n^2-2n}
 {(i+1)(j+1)(2i-1)(2j-1)n(2n-1)}\,.
\end{equation}
For every fixed~$i\ge3$ the coefficient is negative for all sufficiently large~$j$.
In particular~$\beta_{(4,j)}<0$ for~$j\ge37$. Among partitions of length two the
first negative coefficient occurs at~$n=41$.
\end{theorem}
A product of two positive-degree Chern characters can detect at most two
positive-dimensional factors. This isolates~$\beta_{(i,j)}$ once the single-part
coefficient is known. In Section~\ref{sec:pair} we express the two integrals as
averages with the same binomial weights. Their difference has a simpler form than
either average. Allowing partitions of arbitrary length gives a different threshold.
By Proposition~\ref{p:first}, the first failure of positivity occurs in complex
dimension~$24$, with exactly four negative coefficients.

\subsection{Fujiki constants and necklace graphs}
Let~$X$ be an irreducible holomorphic symplectic manifold of dimension~$2n$.
Write~$q_X$ for its primitive integral Beauville--Bogomolov form, positive on
K\"ahler classes. For a polynomial~$P$ in the tangent Chern classes of complex
codimension~$2k\le2n$, the generalized Fujiki constant~$C_X(P)$ is determined
by~\cite[(1)]{BS}
\begin{equation}\label{e:defFu}
 \int_X P\,\alpha^{2n-2k}=C_X(P)q_X(\alpha)^{n-k}
 \qquad(\alpha\in H^2(X,\CC))\,.
\end{equation}
We use~$q_X(\alpha)$ for the quadratic form and suppress~$TX$ in characteristic
classes. We call the deformation types of~$H_n$ and~$K_n$ the two series and
use~$\mathrm{OG6}$ and~$\mathrm{OG10}$ for the types of O'Grady's sixfold and
tenfold.

\begin{theorem}\label{th:fuj}
Suppose~$X$ belongs to either series or has type~$\mathrm{OG6}$ or~$\mathrm{OG10}$.
For every partition~$k=k_1+\cdots+k_r$ with positive parts and~$1\le k\le n$,
\begin{equation}\label{e:FuSign}
 (-1)^k C_X\big(\ch_{2k_1}\cdots\ch_{2k_r}\big)>0\,.
\end{equation}
For~$2\le k\le n$ one also has~$C_X(c_4c_2^{k-2})>0$.
\end{theorem}
This proves the Chern character assertion of Beckmann and Song~\cite[Conjecture
5.7]{BS} for these deformation types. Since~$c_2=-\ch_2$, the ordinary Chern class
assertion follows for the partitions~$(1^k)$ and~$(2,1^{k-2})$. At~$k=n$ these are
cases of~\cite[Question 5.10]{OSV} and~\cite[Conjecture 5.8]{Jiang}. The second case
requires controlling the subtraction in~$c_4=c_2^2/2-6\ch_4$. We do this in
Section~\ref{sec:fuj} by varying~$t_2$ at the specialization giving~$\exp(c_2)$.

For a partition~$\lambda=(\lambda_1,\ldots,\lambda_r)$ of~$k$
set~$c_{2\lambda}=\prod_i c_{2\lambda_i}$. We can reduce the ordinary Chern class
question in both series to a question about top-degree integrals.

\begin{theorem}\label{th:reduce}
For each integer~$d\ge1$ the following conditions are equivalent.
\begin{enumerate}
\item For every~$1\le k\le d$ and~$\lambda\vdash k$, both~$\int_{H_k}c_{2\lambda}$
and~$\int_{K_k}c_{2\lambda}$ are strictly positive.
\item For every~$1\le k\le d$, $\lambda\vdash k$ and~$n\ge k$,
both~$C_{H_n}(c_{2\lambda})$ and~$C_{K_n}(c_{2\lambda})$ are strictly positive.
\end{enumerate}
These conditions hold for~$d=15$. Moreover, for any fixed partition~$\lambda$ the two
constants are strictly positive for all sufficiently large~$n$.
\end{theorem}
Thus the ordinary Chern class assertion of~\cite[Conjecture 5.7]{BS} holds in complex
codimension at most~$30$ throughout the two series, including their deformations. The
bound comes from a finite computation. For a fixed product, eventual positivity
follows from a leading coefficient. Corollary~\ref{c:compare} compares the two Fujiki
constants after division by~$C_X(1)$ and gives the first two corrections to their
limiting ratio.

Let~$\Theta_k$ be the planar trivalent necklace with~$k$ beads, each bead consisting
of two vertices joined by two parallel edges. Join the unused half-edges cyclically
and take the cyclic orders from the plane. Thus~$\Theta_1=\Theta$ has three parallel
edges. Products of graphs denote disjoint union. For a graph~$\Gamma$ with~$2n$
vertices let~$b_\Gamma(X)$ be its Rozansky--Witten invariant in Sawon's
convention~\cite[\S2]{Saw}, recalled in Section~\ref{sec:rw}.

\begin{theorem}\label{th:rw}
For~$1\le k\le n$, the values of~$(-1)^{k-1}b_{\Theta^{n-k}\Theta_k}(X)$ on the two
series are
\begin{align*}
 H_n\colon\quad &2^k[12(n+3)]^{n-k}\big(2(n+11)+(n-1)k(k+3)\big),\\
 K_n\colon\quad &2^k[12(n+1)]^{n-k}(n+1)^2(k+1)(k+2).
\end{align*}
The same values hold under deformation. Moreover, the signed invariant is strictly
positive whenever~$c_2$ is a positive multiple of the class~$q_X^\vee$ obtained by
applying cup product to the inverse of~$q_X$, in particular for~$\mathrm{OG6}$
and~$\mathrm{OG10}$.
\end{theorem}
For~$k\ge2$ this gives Sawon's Conjecture~4~\cite{Saw} for all these deformation
types. Sawon proved the fourfold case and verified the known examples in dimensions
six and eight~\cite[Theorem 7 and \S5]{Saw}. The computation uses the connected
closures of two-wheels studied by Nieper-Wi{\ss}kirchen~\cite[\S\S3.5, 6]{NieRW}.
Their generating function is the logarithm of a series of Fujiki constants of powers
of~$c_2$. Its evaluation uses the same change of variable as the proof of
Theorem~\ref{th:fuj}.

\subsection{The common local calculation}
Oberdieck motivated the series~$\cL$ and~$\cM$ by comparing elliptic genera with a
conjectural Donaldson--Thomas calculation~\cite[\S\S2.2--2.4]{O}. Our proof works
directly with independent character variables. Li, Qin and Wang~\cite[Lemma 3.6 and
Proposition 4.3]{LQW} related equivariant tautological insertions on the affine plane
to disconnected stationary invariants of the projective line relative to~$0$
and~$\infty$. For the tangent bundle a hook identity of Chen, M\"oller and
Zagier~\cite[Theorem 13.5]{CMZ} makes the insertion quadratic in the shifted power
sums of a partition. The correspondence of Okounkov and Pandharipande~\cite{OP,OP2}
identifies these power sums with stationary insertions, which constrain marked points
to lie over specified points of the target.

We apply this quadratic substitution to the partition function before taking its
logarithm. At leading order this changes the variables in the genus-zero potential.
At the next order one must also calculate a determinant. When the odd descendant
sources vanish, the genus-zero Hessian splits into even and odd blocks. The
substitution gives these blocks opposite signs. Their cyclic traces give~$\cM$, while
the equation for the changed variables gives~$\cL$. The genus-one potential combines
with the Jacobian of the change of variable to give the prefactor in~\eqref{e:O}. For
two odd characters on the surface only the leading order is needed. After the signed
coefficient extraction in~\eqref{e:oddlocal}, its second derivatives give the Gram
matrix in Theorem~\ref{th:wz}. For the Kummer series, a rank insertion turns a
derivative of this same genus-zero potential into the single component~$G_1$.

\section{Two coefficients of the local logarithm}\label{sec:local}
The torus action on the affine plane gives a local series with two tangent weights.
Opposite weights detect the Euler number of the surface. The first nonzero variation
of a pair of odd characters detects its other Chern number.

To distinguish the full series from its even specialization, introduce
variables~$y=(y_j)_{j\ge1}$ and put
\begin{equation*}
Z_S(Q;y)=\sum_{d\ge0}Q^d\int_{S^{[d]}}\exp\left(\sum_{j\ge1}y_j\ch_j(TS^{[d]})\right)\,.
\end{equation*}
Thus~$Z_S(Q;y)=\Z_S(Q;t)$ when~$y_{2a}=t_a$ and~$y_{2a-1}=0$ for~$a\ge1$.

For a partition~$\lambda=(\lambda_1\ge\lambda_2\ge\cdots)$ of
size~$|\lambda|=\sum_{i\ge1}\lambda_i$ with finitely many nonzero parts, its boxes
are~$s=(i,j)$ with~$1\le j\le\lambda_i$. Put~$\lambda'_j=\#\{i:\lambda_i\ge j\}$.
Define the arm, leg and hook lengths by
\begin{equation*}
a(s)=\lambda_i-j,\qquad l(s)=\lambda'_j-i,\qquad h_s=a(s)+l(s)+1\,.
\end{equation*}
Let~$x,y'$ be the two tangent weights of the diagonal torus~$(\CC^\times)^2$ at the
origin of~$\CC^2$, viewed as independent variables of complex degree one. For
each~$\lambda$, form the multiset~$\mathcal W_\lambda$ by including for each box the
pair
\begin{equation}\label{e:weights}
-l(s)x+(a(s)+1)y',\qquad (l(s)+1)x-a(s)y'\qquad(s\in\lambda)\,.
\end{equation}
These are the tangent weights at the monomial ideal of shape~$\lambda$
by~\cite[Theorem 2.11, rank one]{NY}. Set~$p_j(\lambda)=\sum_{w\in\mathcal
W_\lambda}w^j/j!$ for~$j\ge0$, including~$p_0=2|\lambda|$. With the empty product
equal to one, define
\begin{equation}\label{e:local}
Z_{\mathrm{loc}}(Q;y\mid x,y')=\sum_\lambda Q^{|\lambda|}
\frac{\exp(\sum_{j\ge1} y_jp_j(\lambda))}{\prod_{w\in\mathcal W_\lambda}w}\,.
\end{equation}
For~$M=\prod_{j\ge1}y_j^{a_j}$ with nonnegative exponents put~$\mathrm{wt}(M)=\sum_j
j a_j$. We take the local logarithm in the variable~$Q$ over~$\Q(x,y')[[y]]$,
interpreting all expressions coefficientwise in~$y$.

\begin{lemma}\label{l:local}
Fix~$d\ge1$ and a monomial~$M$ of weight~$2d$. There are
constants~$\alpha,\beta\in\Q$ depending only on~$d,M$ such that for every smooth
projective surface~$S$,
\begin{align}
[Q^d M]\log Z_{\mathrm{loc}}(Q;y\mid
x,y')&=\alpha+\beta\frac{(x+y')^2}{xy'}\,,\label{e:locab}\\
[Q^d M]\log Z_S(Q;y)&=\alpha e(S)+\beta K_S^2\,.\label{e:globab}
\end{align}
\end{lemma}
\begin{proof}
The local coefficient is homogeneous of degree zero. Write it as~$f(v)$
with~$v=y'/x$. Exchanging the two weights transposes the partition and preserves the
summand, so~$f(v)=f(1/v)$. By~\eqref{e:weights}, the only possible poles away from
zero and infinity are positive rational numbers.

For each of~$\PP^1\times\PP^1$ and~$\PP^2$, localization expresses the series of
equivariant integrals as the product of~\eqref{e:local} over the surface fixed
points, with their respective tangent weights. Indeed, the fixed subscheme is a tuple
of monomial ideals, and the tangent spaces at disjoint supports add.
In~\cite[\S\S3.1--3.2 and \S3.3, p.~23]{WZ} the coordinate weights are~$w_1=-x$,
$w_2=-y'$.

Take the logarithm of the product. Before localization, proper equivariant
pushforward gives polynomials in the two torus parameters. The coefficient of~$Q^dM$
in their logarithmic series is a finite sum of products of such polynomials. Every
product has degree~$\mathrm{wt}(M)-2d=0$. Thus the sum of the local contributions is
constant, and setting the parameters to zero in this global polynomial recovers the
ordinary coefficient in~\eqref{e:globab}.

The four weight pairs~$(\pm x,\pm y')$ on the product show that~$f(v)+f(-v)$ is
constant. Since~$f(-v)$ is regular for positive~$v$, this excludes every positive
pole of~$f$, so~$f$ is a Laurent polynomial with only odd nonconstant powers. On the
plane the three pairs are~$(x,y'),(-x,y'-x),(-y',x-y')$. Hence
\begin{equation*}
f(v)+f(1-v)+f(1-1/v)=\text{constant}\,.
\end{equation*}
If its largest positive exponent were~$m>1$ with coefficient~$b$, the first two terms
together would have coefficient~$mb$ at~$v^{m-1}$ at infinity. The last is regular
there. Thus~$f$ is a linear combination of~$1$ and~$v+v^{-1}$,
giving~\eqref{e:locab}.

Summing the local expression on these two surfaces gives~\eqref{e:globab} by
localization of~$c_2$ and~$c_1^2$. By Ellingsrud--G\"ottsche--Lehn~\cite[Theorem
4.2]{EGL} the global coefficient is a universal linear combination of these numbers.
Take the auxiliary bundle trivial, the tautological class one and the tangent
factor~$\exp(\sum_{j\ge1}y_j w^j/j!)$ for each root~$w$. In each degree~$d$
only~$y_1,\ldots,y_{2d}$ occur globally. For rational specializations of these
variables the two test surfaces determine the universal coefficients uniquely, since
the rows~$(e,K^2)=(4,8),(3,9)$ are independent. Solving this fixed linear system
gives polynomials in the variables, so interpolation proves the assertion for
each~$M$.
\end{proof}

Take an invertible formal parameter~$\hh$, put~$Q=-z$ and
specialize~$(x,y')=(\hh,-\hh)$. Write~$P_k=p_{2k}(\lambda)$ at this specialization
for~$k\ge0$. In Sections~\ref{sec:local}--\ref{sec:heat} we adjoin the rank
variable~$t_0$ to~$t$, with~$t=0$ setting all the variables to zero. Define
\begin{equation}\label{e:phi}
\Phi(z,t;\hh)=\log\sum_\lambda
\frac{(z/\hh^2)^{|\lambda|}}{\prod_{s\in\lambda}h_s^2}
\exp\left(\sum_{k\ge0}t_kP_k\right)\,.
\end{equation}
Each pair contributes~$-\hh^2 h_s^2$ to the denominator, accounting for the sign
of~$z$. The power of~$\hh$ in degree~$d$ with monomial~$\prod_k t_k^{m_k}$
is~$2\sum_k k m_k-2d$. Extracting~$\hh^0$ therefore imposes the weight condition of
Lemma~\ref{l:local}. At opposite weights~\eqref{e:locab} reduces to~$\alpha$. Hence
for projective~$S$ with~$K_S^2=0$ we have
\begin{equation}\label{e:globalK}
\log\Z_S(-z;t)=e(S)[\hh^0]\Phi(z,t;\hh)\big|_{t_0=0}\,.
\end{equation}

\begin{lemma}\label{l:odd}
The universal coefficient in~\eqref{e:oddgoal} satisfies
\begin{equation}\label{e:oddlocal}
B_{ij}=\frac{(-1)^{i+j}}4[z^{i+j-1}\hh^{-2}]
\left.\frac{\partial^2\Phi}{\partial t_{i-1}\partial t_{j-1}}\right|_{t=0}
\qquad(i,j\ge1)\,.
\end{equation}
\end{lemma}
\begin{proof}
Set~$d=i+j-1$ and take~$\partial_{y_{2i-1}}\partial_{y_{2j-1}}$ at zero in the two
logarithms of Lemma~\ref{l:local}. This convention includes the factor~$2$
when~$i=j$. The global first derivatives vanish by dimension and~$Z_S(Q;0)=1$, so the
global second derivative in degree~$d$ is the required integral.

Now put~$(x,y')=(\hh,-\hh+c)$. Each pair in~\eqref{e:weights} has sum~$c$, and
expansion at~$c=0$ gives
\begin{equation*}
p_{2i-1}(\lambda)=\tfrac12 c P_{i-1}+O(c^2)\,.
\end{equation*}
Indeed the derivatives of the two weights sum to one and their even powers at zero
agree. This is the first-order part of the odd-to-even substitution
in~\cite[Proposition 4.1]{WZ}. The Euler denominators are invertible at~$c=0$
over~$\Q(\hh)$.

For the local series write~$Z=Z_{\mathrm{loc}}$, $Z_i=\partial_{y_{2i-1}}Z$
and~$Z_{ij}=\partial_{y_{2j-1}}Z_i$. At~$y=0$ the series~$Z$ begins with~$1+Q/(xy')$.
In particular we must retain both denominators in
\begin{equation*}
\partial_{y_{2i-1}}\partial_{y_{2j-1}}\log Z
=\frac{Z_{ij}}{Z}-\frac{Z_iZ_j}{Z^2}\,.
\end{equation*}
Both numerators are divisible by~$c^2$, so in computing this coefficient we may
set~$c=0$ in the denominators. The differentiated version of~\eqref{e:locab} thus
has~$\alpha=0$. At~$Q=-z$, replacing each odd insertion by its linear term gives
\begin{equation*}
(-1)^d\beta\,\frac{c^2}{\hh(-\hh+c)}
=\frac{c^2}{4}[z^d]\left.\partial_{t_{i-1}}\partial_{t_{j-1}}\Phi\right|_{t=0}
+O(c^3)\,.
\end{equation*}
Here~$\beta$ includes the derivative multiplicity and equals~$B_{ij}$
by~\eqref{e:globab} and~\eqref{e:oddgoal} applied to~$\PP^2$. Comparing the
coefficients of~$c^2\hh^{-2}$ gives~\eqref{e:oddlocal}, since~$d+1=i+j$.
\end{proof}

\section{From hooks to stationary invariants}\label{sec:gw}
At opposite weights the hook lengths occur in pairs with opposite signs. A quadratic
identity for their generating series lets us use the stationary Gromov--Witten theory
of~$\PP^1$. We first compute with linear insertions. Section~\ref{sec:heat} will
implement the quadratic expression by differentiation.

\subsection{The quadratic expression}
For a partition~$\lambda$ use the Laurent series of Chen, M\"oller and
Zagier~\cite[(64)--(65)]{CMZ}
\begin{equation*}
W_\lambda(v)=\frac{1}{2\sinh(v/2)}+
\sum_{i\ge1}\left(\ee^{(\lambda_i-i+1/2)v}-\ee^{(-i+1/2)v}\right)\,.
\end{equation*}
Each summand in the finite difference has zero constant term. The pole
of~$W_\lambda(v)$ has residue one. Define the functions~$E_a$ for~$a\ge0$ and~$O_a$
for~$a\ge1$ of~$\lambda$ by
\begin{equation}\label{e:obs}
\hh v W_\lambda(\hh v)=\sum_{a\ge0} E_a v^{2a}+\sum_{a\ge1}O_a v^{2a+1}\,.
\end{equation}
In particular~$E_0=1$ and~$E_1=\hh^2(|\lambda|-1/24)$. Write~$\varnothing$ for the
empty partition. The hook identity~\cite[Theorem 13.5, (149)--(151)]{CMZ}, also used
in~\cite[Theorem 2.4]{WZ}, is
\begin{equation*}
\sum_{s\in\lambda}\big(\ee^{h_s v}+\ee^{-h_s v}\big)
=-W_\lambda(v)W_\lambda(-v)+W_\varnothing(v)W_\varnothing(-v)\,.
\end{equation*}
Substituting~$\hh v$ and multiplying by~$\hh^2v^2$ gives, for~$k\ge0$,
\begin{equation}\label{e:quad}
\hh^2 P_k=D_k(\lambda)-D_k(\varnothing),\qquad
D_k=\sum_{\substack{a,b\ge0\\a+b=k+1}}E_aE_b
-\sum_{\substack{a,b\ge1\\a+b=k}}O_aO_b\,.
\end{equation}
Indeed, the product of the series in~\eqref{e:obs} at~$v$ and~$-v$ is the square of
its even part minus the square of its odd part. Extracting~$v^{2k+2}$ gives the two
ordered sums in~$D_k$. At~$k=0$ the difference is~$2\hh^2|\lambda|$, as required by
the rank convention.

In~$\Phi$ the empty partition contributes the
correction~$-\sum_{k\ge0}t_kD_k(\varnothing)/\hh^2$. Its~$k$th term is proportional
to~$t_k\hh^{2k}$. The only term of order~$\hh^0$ is~$t_0/12$, removed by
setting~$t_0=0$ in~\eqref{e:globalK}. The second derivative in~\eqref{e:oddlocal}
kills the entire correction.

\subsection{The linear potential}
Use variables~$s_a$ for~$E_a$ and~$r_a$ for~$O_a$, with the ranges in~\eqref{e:obs}.
Define
\begin{equation}\label{e:linear}
F=\log\sum_\lambda\frac{(z/\hh^2)^{|\lambda|}}{\prod_{s\in\lambda}h_s^2}
\exp\left(\frac{\sum_{a\ge0}s_a E_a+\sum_{a\ge1}r_a O_a}{\hh^2}\right)\,.
\end{equation}
We may work with finitely many variables at a time and retain any finite set of
derivatives by keeping their variables before specializing. All expansions are
formal. At fixed degree in~$z$ and fixed source monomial the powers of~$\hh$ are
bounded below.

Let~$H\in H^2(\PP^1,\Q)$ be the point class with~$\int_{\PP^1}H=1$, and let~$\one$
denote the unit. For~$g,d,m\ge0$, use the moduli space~$\overline{\mathcal
M}_{g,m}(\PP^1,d)$ of connected stable maps of genus~$g$ and degree~$d$ with~$m$
markings. Write~$\mathbf x=(x_1,\ldots,x_m)$ for the markings. For~$1\le i\le m$
define
\begin{equation*}
\ev_i\colon\overline{\mathcal M}_{g,m}(\PP^1,d)\longrightarrow\PP^1,\quad
[f,\mathbf x]\longmapsto f(x_i),\qquad
\psi_i=c_1(L_i),\quad L_i|_{[f,\mathbf x]}=T^*_{x_i}C\,.
\end{equation*}
Here~$f\colon C\to\PP^1$ is the map from the marked curve~$C$.
With~$\gamma_i\in\{\one,H\}$ and~$b_i\ge0$ our convention is
\begin{equation}\label{e:gw}
\left\langle\prod_{i=1}^m\tau_{b_i}(\gamma_i)\right\rangle_{g,d}
=\int_{[\overline{\mathcal M}_{g,m}(\PP^1,d)]^{\rm vir}}
\prod_{i=1}^m\psi_i^{b_i}\ev_i^*(\gamma_i)\,.
\end{equation}
Here the integral uses the virtual fundamental class. Stability requires a finite
automorphism group of the marked map. We set the degree-zero terms with~$2g-2+m\le0$
to zero and retain positive-degree stable maps even when the underlying marked curve
is unstable. The virtual complex dimension is~$2g-2+2d+m$~\cite[\S3]{NS}. We
abbreviate~$\tau_0(\gamma)$ to~$\gamma$ and extend the brackets multilinearly to sums
of insertions. An insertion is stationary if~$\gamma=H$ and primary if~$b=0$.

\begin{lemma}\label{l:op}
For~$A=\sum_{a\ge1}(s_a\tau_{2a-2}(H)+r_a\tau_{2a-1}(H))$ one has
\begin{equation}\label{e:op}
F=\sum_{g\ge0}\hh^{2g-2} F_g,\qquad
F_g=\delta_{g0}s_0+\sum_{d,m\ge0}\frac{z^d}{m!}\br{A^m}_{g,d}\,,
\end{equation}
where~$\delta_{g0}$ is one for~$g=0$ and zero otherwise.
\end{lemma}
\begin{proof}
For a partition~$\lambda$ of~$d$, let~$\dim\lambda$ denote the dimension of the
associated irreducible representation of the symmetric group on~$d$ letters. The
hook-length formula~\cite[Theorem 1]{FRT}
gives~$\dim\lambda/d!=\prod_{s\in\lambda}h_s^{-1}$.
Put~$\omega_b(\lambda)=[v^{b+1}]W_\lambda(v)$ for~$b\ge0$. The disconnected formula
of Okounkov and Pandharipande for~$\PP^1$ reads
\begin{equation*}
\left\langle\prod_{i=1}^m\tau_{b_i}(H)\right\rangle^{\bullet}_{d}
=\sum_{\lambda\vdash d}\left(\frac{\dim\lambda}{d!}\right)^2
\prod_{i=1}^m \omega_{b_i}(\lambda)\,.
\end{equation*}
The superscript allows disconnected domains and sums over the genera compatible with
dimension. See~\cite[(0.14), (0.17), (0.25)--(0.26)]{OP}, \cite[\S3.3, Proposition
11]{OP2} and~\cite[(3-9)]{NS}. The convention in~\cite[\S\S1.2.2--1.2.4]{OP2} allows
unmarked components. Its unstable two-point correction vanishes in the nonequivariant
limit, and the one-point pole has exponent~$-1$, outside the powers~$b+1$ extracted
here.

By~\eqref{e:obs} the coefficient of~$s_a$ or~$r_a$ in the exponent
of~\eqref{e:linear} is~$\hh^b \omega_b(\lambda)$ for~$b=2a-2$ or~$2a-1$,
respectively, when~$a\ge1$. On a connected component of degree~$d'$ carrying the
marks in~$I$, the virtual dimension condition gives
\begin{equation*}
\sum_{i\in I}b_i-2d'=2g-2\,,
\end{equation*}
where~$g$ is the genus of that component. This is its exponent of~$\hh$ after
including the degree factor. Distributing the labelled marks among the components and
dividing by the factorials for permutations of identical components gives the
exponential of the connected series. The logarithm in~\eqref{e:linear} therefore
selects exactly one component.

For example, with no marks, the identity~$\sum_{\lambda\vdash d}(\dim\lambda)^2=d!$
for the regular representation gives~$\exp(z/\hh^2)$ before taking the logarithm. The
connected term~$z/\hh^2$ counts the unique unmarked degree-one map of genus zero up
to isomorphism. Finally~$E_0=1$ contributes~$s_0/\hh^2$ directly.
\end{proof}

\subsection{Transport of the two-point functions}
Set all~$r_a=0$. For~$a\ge0$ put~$X_a=s_{a+1}$ and~$\partial_a=\partial/\partial X_a$
at fixed~$z$. In particular~$\partial_0$ differentiates in~$s_1$, while~$s_0$ couples
to the constant~$E_0$. For a fixed product~$B$ of insertions define
\begin{equation*}
\br{B}_g=\sum_{d,m\ge0}\frac{z^d}{m!}
\left\langle B\left(\sum_{a\ge0}X_a\tau_{2a}(H)\right)^m\right\rangle_{g,d}\,.
\end{equation*}
Put~$u=\br{\one\,\one}_0$ and~$q=z\exp(u)$. Here~$q$ depends on the linear sources.
Its specialization in Section~\ref{sec:O} will be the variable in Theorem~\ref{th:O}.
Define vectors~$m(q),b(q)$ and symmetric matrices~$C(q),J(q)$ indexed by nonnegative
integers by
\begin{align}
m_a&=\frac{q^a}{a!^2},\qquad b_a=a m_a,\qquad
C_{ab}=\frac{ab}{a+b}m_a m_b\quad(a+b>0),\qquad C_{00}=0\,,\label{e:m}\\
J_{ab}&=\frac{q^{a+b-1}}{(a+b-1)(a-1)!^2(b-1)!^2}\quad(a,b\ge1),\qquad
J_{a0}=J_{0a}=0\,.\label{e:j}
\end{align}
For~$a,b\ge1$, the coefficients of the monomials~$C_{ab}$ and~$J_{ab}$ agree,
respectively, with the entries indexed by~$(2a,2b)$ and~$(2a-1,2b-1)$
in~\cite[(2.6)]{O}. All vector and matrix identities below are interpreted after
setting all but finitely many~$X_a$ to zero. A derivative in a given variable is
always taken before that variable is set to zero.

\begin{prop}\label{p:transport}
At~$r=0$, let~$G_a=\partial F_0/\partial s_a$ for~$a\ge0$. Here the~$G_a$ are
functions of the independent sources~$X$ and~$z$ before the specialization
in~\eqref{e:fixed}. Then
\begin{equation}\label{e:transport}
u=m^\trp X,\qquad G=m-CX,\qquad
F_1=-\frac{u}{24}-\frac1{12}\log(1-b^\trp X)\,.
\end{equation}
The first derivatives of~$F_0$ in~$r$ vanish there. Its Hessian in~$(s,r)$ is block
diagonal with blocks~$J$ and~$(C_{ab})_{a,b\ge1}$.
\end{prop}

\begin{proof}
We first determine the two-point functions by varying~$X$ with~$u$ fixed. We then
integrate their values to obtain the gradient of~$F_0$ and use the genus-one
recursion for~$F_1$.

The dimension condition in~\eqref{e:gw} says that the sum of the descendant indices
equals~$2g-2+2d$ plus the number of unit insertions. A stationary invariant with
exactly one odd descendant index therefore vanishes. This proves the vanishing of
the~$r$-gradient and the mixed Hessian block. For~$a\ge1$
put~$\rho_a=\br{\tau_{2a-1}(H)\,\one}_0$. For any two fixed insertions~$B_1,B_2$ the
genus-zero topological recursion relation~\cite[(3-7)]{NS} yields
\begin{equation}\label{e:trr}
\partial_a\br{B_1 B_2}_0=\rho_a\partial_0\br{B_1 B_2}_0\,.
\end{equation}
The basis~$(\one,H)$ has dual basis~$(H,\one)$. The term for the second choice at the
node contains~$\br{\tau_{2a-1}(H)\,H}_0=0$ by parity. Degrees add across the node, so
the recursion holds with the powers of~$z$ included. Taking~$B_1=B_2=\one$
gives~$\partial_a u=\rho_a\partial_0u$. On the locus~$X_{a>0}=0$ one has~$u=X_0$
because only the degree-zero three-point integral~$\br{\one\,\one\,H}_{0,0}=1$
survives. Indeed dimension forces degree zero, and the product of two point classes
on a constant map vanishes.

It follows that~$\partial_0u$ has constant term one. We can replace~$X_0$ by~$u$ as a
formal coordinate, keeping~$z$ fixed. In these coordinates
\begin{equation*}
\left.\frac{\partial X_0}{\partial X_a}\right|_u
=-\frac{\partial_a u}{\partial_0u}=-\rho_a,\qquad
\left.\frac{\partial}{\partial X_a}\right|_u=\partial_a-\rho_a\partial_0
\qquad(a\ge1)\,.
\end{equation*}
By~\eqref{e:trr} every genus-zero two-point function is independent of the higher
coordinates at fixed~$u$. Its value at general~$X$ is therefore obtained by
evaluating it on the primary locus~$X_{a>0}=0$ and replacing~$X_0$ by~$u$.

The distinction matters for the degree. In~$\rho_a$ the coefficient
of~$\prod_{j\ge0}X_j^{d_j}$ has curve degree~$a+\sum_j j d_j$, which reduces to~$a$
on the primary locus. There the string equation removes the unit, lowering~$2a-1$
to~$2a-2$. By the divisor equation each additional primary insertion multiplies the
invariant by~$a$, since~$H^2=0$~\cite[(3-4)--(3-5)]{NS}. The initial
value~$\br{\tau_{2a-2}(H)}_{0,a}=1/a!^2$~\cite[(4-2)]{NS} gives
\begin{equation*}
\rho_a\big|_{X_{j>0}=0}=\frac{z^a\exp(aX_0)}{a!^2},
\qquad \rho_a=\frac{(z\exp u)^a}{a!^2}=m_a(q)\,.
\end{equation*}
The derivatives of~$X_0$ at fixed~$u$ are now independent of~$X_{a>0}$. Integrating
from the primary locus yields~$X_0=u-\sum_{a\ge1}m_a X_a$, or~$u=m^\trp X$.

For~$a,b\ge1$ the primary-locus degrees of the two stationary insertions with
indices~$(2a-2,2b-2)$ and~$(2a-1,2b-1)$ are~$a+b-1$ and~$a+b$, respectively. At~$X=0$
the two-point formulas~\cite[(4-3)]{NS} give~$J_{ab}(z)$ and~$C_{ab}(z)$. The divisor
equation and the coordinate change replace each factor~$z^d$ by~$z^d\exp(du)=q^d$.
This proves the Hessian formula, including the zero row and column of~$J$ since~$s_0$
occurs linearly.

For a one-point function the derivative at fixed~$u$ need not vanish. For~$a,j\ge1$
the Hessian just computed gives
\begin{equation*}
(\partial_j-m_j\partial_0)G_a=J_{a,j+1}-m_j J_{a,1}
=\left(\frac{a^2}{a+j}-a\right)m_a m_j=-C_{aj}\,.
\end{equation*}
On the primary locus~$G_a=m_a$ by the one-point value and the divisor equation.
Together with~$G_0=1$ this gives~$G=m-CX$.

Finally genus-one recursion~\cite[(3-8)]{NS} gives
\begin{equation*}
(\partial_a-\rho_a\partial_0)F_1=\tfrac1{12}\partial_0\rho_a\qquad(a\ge1)\,.
\end{equation*}
The two contractions at the nonseparating node coincide, giving the factor~$2/24$.
The second separating term vanishes by parity. Differentiating~$\partial_a
u=\rho_a\partial_0u$ in~$X_0$ and dividing by~$\partial_0u$ gives
\begin{equation*}
(\partial_a-\rho_a\partial_0)\log(\partial_0u)=\partial_0\rho_a\,.
\end{equation*}
Thus~$F_1-\log(\partial_0u)/12$ depends only on~$u$ and~$z$. On the primary
locus~$\partial_0u=1$ and~$F_1=-u/24$. Indeed, dimension forces degree zero and only
a single point class survives, with value~$-1/24$ by~\cite[(0.26)]{OP}.
Thus~$F_1=-u/24+\log(\partial_0u)/12$. Differentiating~$u=m^\trp X$ at fixed~$z$ and
using~$\partial_0m_a=b_a\partial_0u$ gives~$\partial_0u=1+(b^\trp X)\partial_0u$,
hence~$\partial_0u=(1-b^\trp X)^{-1}$, proving~\eqref{e:transport}.
\end{proof}

\section{Quadratic insertions}\label{sec:heat}
The two sums in~\eqref{e:quad} act on the linear partition function by second
derivatives. Exponentiating this operator gives a formal heat equation. Its leading
term changes the variables in the genus-zero potential and gives~$\cL$. The next term
contains a determinant whose two blocks contribute to~$\cM$.

For an integer~$h\ge1$ let~$p=(p_1,\ldots,p_h)^\trp$ be a column of independent
variables and~$t$ a finite list of parameters. In this section~$p$ denotes source
variables, distinct from the functions~$p_j(\lambda)$ of Section~\ref{sec:local}.
Let~$K$ be a symmetric~$h\times h$ matrix whose entries are homogeneous linear forms
in~$t$ with rational coefficients. Put~$\epsilon=\hh^2$
and~$\nabla=(\partial_{p_i})_{1\le i\le h}$. For~$F_g\in\Q[[z,p]]$ with~$F_g(0,0)=0$,
let~$F=\sum_{g\ge0}\epsilon^{g-1}F_g$ and introduce the formal variable~$\tau$.
Define~$U=U(\tau,p)$ by
\begin{equation}\label{e:heat}
\exp U(\tau,p)=\exp\left(\tfrac12\tau\epsilon\,\nabla^\trp K\nabla\right)\exp F(p)\,.
\end{equation}
We suppress~$z$ and work in~$\Q((\epsilon))[\tau][[z,p,t]]$. Initially the lower
bound on the exponent of~$\epsilon$ may depend on the monomial in~$z,p,t$. A term of
total degree~$r$ in~$t$ comes from exactly~$2r$ derivatives in~$p$ and has a
factor~$\tau^r$. The right side has constant term one in~$z,p,t$ together, so its
formal logarithm exists. The same homogeneity in~$\tau,t$ holds after taking the
logarithm, allowing~$\tau=1$.

\begin{lemma}\label{l:heat}
There are no powers below~$\epsilon^{-1}$ in~$U$.
Write~$U=\epsilon^{-1}U_0+U_1+O(\epsilon)$. Let~$\xi$ be the unique solution
congruent to~$p$ modulo~$t$ of
\begin{equation}\label{e:stat}
\xi=p+\tau K\nabla F_0(\xi)\,.
\end{equation}
Writing~$v=\nabla F_0(\xi)$ and~$\mathsf H=\nabla^2 F_0(\xi)$, one has
\begin{align}
U_0&=F_0(\xi)-\tfrac12\tau v^\trp K v\,,\label{e:tree}\\
U_1&=F_1(\xi)-\tfrac12\log\det(I-\tau K \mathsf H)\,.\label{e:cycle}
\end{align}
\end{lemma}
\begin{proof}
Differentiating~\eqref{e:heat} gives
\begin{equation*}
\partial_\tau U=\tfrac12(\nabla U)^\trp K\nabla U\,\epsilon+
\tfrac12\epsilon\Tr(K\nabla^2U),\qquad U(0,p)=F(p)\,.
\end{equation*}
The coefficient of~$\tau^r$ on the right determines that of~$\tau^{r+1}$ in~$U$.
Suppose the coefficients through order~$r$ contain no powers of~$\epsilon$
below~$-1$. Before multiplication by~$\epsilon$, the quadratic term starts at worst
at power~$-2$ and the trace at power~$-1$. Thus the bound also holds at order~$r+1$.
The initial value starts the induction. The equation for~$U_0$ is~$\partial_\tau
U_0=(\nabla U_0)^\trp K\nabla U_0/2$. Iteration of~\eqref{e:stat} determines~$\xi$,
since each substitution gains a degree in~$t$. With~$K$ and~$z$ fixed, the
differential of the right side of~\eqref{e:tree} is~$v^\trp\dd p+\tfrac12 v^\trp K
v\,\dd\tau$ by~\eqref{e:stat}. This proves~\eqref{e:tree} and~$\nabla U_0=v$.

For the next coefficient the equation becomes
\begin{equation*}
(\partial_\tau-v^\trp K\nabla)U_1=\tfrac12\Tr(K\nabla^2 U_0)\,.
\end{equation*}
The operator on the left differentiates at fixed~$\xi$, because~$p=\xi-\tau K v$.
Differentiation in~$p$ gives~$\nabla^2 U_0=\mathsf H(I-\tau K \mathsf H)^{-1}$. At
fixed~$\xi$ the matrix~$\mathsf H$ is constant. The identity
\begin{equation*}
-\log\det(I-\tau K \mathsf H)=\sum_{r\ge1}\frac{\tau^r}{r}\Tr((K \mathsf H)^r)
\end{equation*}
shows that the right side of the transport equation is the~$\tau$-derivative
of~$-\tfrac12\log\det(I-\tau K \mathsf H)$. The initial value yields~\eqref{e:cycle}.
\end{proof}

\subsection{The two blocks}
Take~$p=(s,r)$ as in~\eqref{e:linear}. Fix~$N\ge1$ and set~$t_k=0$ outside~$0\le k\le
N$. Use indices~$0,\ldots,N+1$ for~$s$ and~$1,\ldots,N$ for~$r$. Define
\begin{equation}\label{e:blocks}
A_{ij}=t_{i+j-1},\qquad T_{ij}=t_{i+j},\qquad
K=2\diag(A,-T_+)\,,
\end{equation}
where~$A$ has the~$s$ indices,~$T$ has indices~$0,\ldots,N$, and a subscript~$+$
restricts to~$1,\ldots,N$. In particular~$A_{00}=0$. Acting on each summand before
taking the logarithm, each source derivative multiplies the summand by its observable
divided by~$\epsilon$. Equations~\eqref{e:quad} and~\eqref{e:heat} now give
\begin{equation}\label{e:link}
\Phi=U(1,0)-\epsilon^{-1}\sum_{k=0}^N t_kD_k(\varnothing)\,.
\end{equation}
The last even source~$s_{N+1}$ is necessary because~$A_{N+1,0}=t_N$. Its presence
accounts for the terms in~$D_N$ with one index zero.

At~$(\tau,p)=(1,0)$ the odd coordinates of~$\xi$ vanish by iteration, since the odd
gradient vanishes whenever the odd sources are zero. Call the even
coordinates~$\xi_a$ and put~$X_a=\xi_{a+1}$ for~$0\le a\le N$. In the following
formulas~$G,m,b,C$ are restricted to indices~$0,\ldots,N$ when multiplied by~$T$
or~$X$. The equation for~$\xi_0$ can involve~$G_{N+1}$, but~$s_0$ enters~$F_0$
linearly and is absent from~$F_1$. In the other rows~$A_{a+1,j}=T_{aj}$ for~$0\le
a,j\le N$ and~$A_{a+1,N+1}=0$. Proposition~\ref{p:transport} therefore
converts~\eqref{e:stat} into
\begin{equation}\label{e:fixed}
X=2TG,\qquad G=m-CX,\qquad u=m^\trp X,\qquad q=z\exp(u)\,.
\end{equation}
For the determinant, take~$J$ on the full index set~$0,\ldots,N+1$ of~$A$.
Put~$V=1-b^\trp X$. By~\eqref{e:cycle} and~\eqref{e:link}, at~$t_0=0$ we obtain
\begin{equation}\label{e:U1}
[\hh^0]\Phi=-\frac{u}{24}-\frac{\log V}{12}
-\frac12\log\det(I-2JA)-\frac12\log\det(I+2C_+T_+)\,.
\end{equation}
In moving the Hessian to the left inside each determinant we used cyclic invariance
of traces.

To see why these computations are compatible as~$N$ increases, enlarge the matrices
and then set all new~$t_k$ to zero. Every new row and column of~$K$ vanishes.
At~$p=0$ the new coordinates of~$\xi$ vanish by~\eqref{e:stat}, and the old
coordinates solve the same equations as before. The larger Hessian may have nonzero
new entries, but the new rows of~$K\mathsf H$ vanish. Ordering the old indices first
makes~$I-\tau K\mathsf H$ block upper triangular with an identity block on the new
indices. The determinant and both coefficients of~$U$ in Lemma~\ref{l:heat} are
unchanged. We use only finite determinants throughout.

\section{The change of variable and the two determinants}\label{sec:O}
We now take~$t_0=0$. Keep the truncation~$t_k=0$ for~$k>N$ in all series. In the next
two lemmas we take~$q$ as an independent variable and solve the first three equations
of~\eqref{e:fixed} for~$X,G,u$. The fourth then recovers~$z=q\exp(-u)$.
Write~$D_q=q\,\dd/\dd q$ with~$t$ held fixed.

\begin{lemma}\label{l:chain}
With~$V=1-b^\trp X$ as above,
\begin{equation}\label{e:chain}
u=-2\cL(q),\qquad 1-q\frac{\dd u}{\dd q}=V^2\,.
\end{equation}
\end{lemma}
\begin{proof}
For the finite truncation of Section~\ref{sec:heat} put~$W=(I+2TC)^{-1}2T$. The
inverse exists because~$T$ has positive degree in~$t$. Each term~$T(CT)^j$ in the
geometric expansion is symmetric, so~$W^\trp=W$. Then~$X=Wm$ and
\begin{equation*}
u=m^\trp Wm=\sum_{r\ge1}(-1)^{r-1}2^r m^\trp T(CT)^{r-1}m\,.
\end{equation*}
The two endpoints of this matrix product supply~$m_{\ell_r}m_{k_r}=w_r$. Reading from
the left, the successive~$T$ factors have
entries~$T_{\ell_{i-1},k_i}=t_{k_i+\ell_{i-1}}$, and between
them~$C_{k_i,\ell_i}=k_i\ell_i w_i/(k_i+\ell_i)$ for~$i<r$ with positive indices. All
terms involving a zero index in~$C$ vanish. This gives exactly~$-2\cL$ with the
stated end convention.

We have~$D_q m=b$ and~$D_q C=bb^\trp$ by~\eqref{e:m}. Differentiating~$(I+2TC)X=2Tm$
gives~$D_q X=Wb(1-b^\trp X)=WbV$. By symmetry,
\begin{equation*}
D_q u=b^\trp X+m^\trp WbV=(1-V)(1+V)\,.
\end{equation*}
This proves both identities.
\end{proof}

\begin{lemma}\label{l:cycles}
Under the same truncation,
\begin{equation}\label{e:cycles}
-\tfrac12\log\det(I-2JA)-\tfrac12\log\det(I+2C_+T_+)=\cM(q)\,.
\end{equation}
\end{lemma}
\begin{proof}
At fixed~$q$, each factor~$JA$ or~$C_+T_+$ is linear in~$t$. The part of ordinary
total degree~$r\ge1$ in~$t$ on the left is~$2^{r-1}/r$ times
\begin{equation*}
\Tr((JA)^r)+(-1)^r\Tr((C_+T_+)^r)\,.
\end{equation*}
In the first trace the row~$0$ of~$J$ is zero. Pair~$J_{k_i+1,\ell_i}$
with~$A_{\ell_i,k_{i+1}+1}$ for each cyclic step. For~$k_i\ge0$ and~$\ell_i\ge1$
these entries are
\begin{equation*}
J_{k_i+1,\ell_i}=\frac{\ell_i^2 w_i}{k_i+\ell_i},\qquad
A_{\ell_i,k_{i+1}+1}=t_{\ell_i+k_{i+1}}\,.
\end{equation*}
The second trace instead pairs~$C_{k_i,\ell_i}$ with~$T_{\ell_i,k_{i+1}}$ for
positive indices, replacing~$\ell_i^2$ by~$k_i\ell_i$. A term with~$\ell_i=0$
contributes zero to both expressions, and a term with~$k_i=0$ contributes zero to the
second. We may therefore sum over the common domain~$k_i,\ell_i\ge0$, $k_i+\ell_i>0$
of~\eqref{e:M}. In a nonzero term~$\ell_i+k_{i+1}\le N$ for each~$i$, so every
required matrix entry is present. The products have numerators~$R^2$ and~$PR$
respectively, and their common variable factor is~$Y$. This proves~\eqref{e:cycles}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:O}]
First take~$S$ projective. Its canonical bundle is trivial and~$e(S)=24$ by the
Noether formula for a K3 surface~\cite[Chapter 1, \S2.4]{Huy}. By~\eqref{e:globalK},
\eqref{e:U1} and Lemmas~\ref{l:chain} and~\ref{l:cycles},
\begin{equation}\label{e:log}
\log\Z_S(-z;t)=-u-2\log V+24\cM(q),\qquad z=q\ee^{-u}\,.
\end{equation}
By~\eqref{e:L}, $u$ has zero constant term in~$q$. Thus~$z(q)=q+O(q^2)$ admits a
formal inverse~$q(z)$, and substitution gives the unique solution of~\eqref{e:fixed}
at fixed~$z$ by~\eqref{e:stat}. Hence~$Q=-z=-q\exp(2\cL(q))$ gives the specified
change of variable. The series~$V$ has constant term one in~$q$. By~\eqref{e:chain},
$\dd Q/\dd q=-\ee^{-u}(1-D_q u)=-\ee^{-u}V^2$, so
\begin{equation*}
-\frac{Q^2}{q^2}\frac{\dd q}{\dd Q}=\frac{\ee^{-u}}{V^2}\,.
\end{equation*}
Exponentiating~\eqref{e:log} proves~\eqref{e:O}. For a fixed coefficient of~$q^d$
in~$\cL$ or~$\cM$, the sum of the indices of its~$t$ factors
is~$\sum_i(k_i+\ell_i)=d$. Thus~$N\ge d$ suffices. Inversion and substitution up to
degree~$d$ in~$Q$ use only these finitely many indices, as does~\eqref{e:Z}.

Every complex K3 surface deforms over a smooth local base to a projective
one~\cite[Chapter 7, \S1, proof of Theorem 1.1]{Huy}. For each~$n$, the relative
Douady space of length~$n$ subschemes is smooth over this base and locally
differentiably trivial with compact fibers~\cite[p.~778, before Lemma 2]{Beauville}.
On a projective fiber it is the analytification of the Hilbert scheme. Fiber
integrals of polynomials in the Chern classes of the relative tangent bundle are
locally constant, so each coefficient of~\eqref{e:Z} is invariant under this
deformation. Thus the same formula holds in the analytic case.
\end{proof}

\begin{example}\label{ex:two}
To order two, the terms of length one in~\eqref{e:L} give~$-2qt_1-\tfrac32q^2 t_2$.
At length two the only surviving tuple at this order has~$k_1=\ell_1=1$
and~$k_2=\ell_2=0$, contributing~$q^2t_1^2$. In~\eqref{e:M} the length-one terms
give~$qt_1+\tfrac12q^2t_2$ and the length-two term has both~$k_i=0$ and
both~$\ell_i=1$, giving~$q^2t_1^2$. Thus~$q=z+4z^2t_1+O(z^3)$. Substitution
into~\eqref{e:log}, using~$V^2=1+2D_q\cL$, gives
\begin{equation*}
\log\Z_S(-z;t)=24zt_1+z^2(15t_2+126t_1^2)+O(z^3)\,.
\end{equation*}
Exponentiation gives~$\int_{S^{[2]}}\ch_4=15$
and~$\int_{S^{[2]}}\ch_2^2=2(126+24^2/2)=828$ for a K3 surface, with tangent
arguments suppressed. These agree with the Chern numbers~$\int c_4=324$ and~$\int
c_2^2=828$ in~\cite[Remark 5.5]{EGL}, since~$\ch_2=-c_2$ and~$\ch_4=(c_2^2-2c_4)/12$
here.
\end{example}

\section{Positivity of the logarithm}\label{sec:pos}
The alternating signs in~$\cL$ make it difficult to use the inverse change of
variable term by term. We keep~$z$ fixed and first prove positivity of the solution
of~\eqref{e:fixed}. Throughout this section~$t_0=0$. For real formal series we
write~$A\succeq B$ if~$[M](A-B)\ge0$ for every monomial~$M$, entrywise for vectors
and matrices. We work at finite~$N$ as in Section~\ref{sec:heat}. To test a
coefficient it suffices to keep all~$t_k$ through the largest index in its monomial.

\begin{lemma}\label{l:mono}
As series in~$z,t$, the solution of~\eqref{e:fixed} satisfies
\begin{equation*}
X\succeq0,\qquad 0\preceq G\preceq m(q),\qquad
u\succeq 2\sum_{i\ge1} t_i m_i(z),\qquad q=z\exp(u)\,.
\end{equation*}
\end{lemma}
\begin{proof}
First regard~$X$ as independent. Iterating~$u=\sum_{a\ge0}X_a z^a\exp(au)/a!^2$ from
zero proves nonnegativity in~$z,X$, because each substitution fixes one more degree
in~$X$. Hence~$q$ and~$J(q)$ have nonnegative coefficients. At fixed~$z$ we
have~$\partial G_a/\partial X_j=J_{a,j+1}(q)$ by Proposition~\ref{p:transport}. The
constant term in~$X$ is~$m_a(z)$. For any nonconstant monomial in~$X$, choose a
variable occurring with positive exponent. The corresponding partial derivative
multiplies its coefficient by that exponent. Since the entries of~$J(q)$ are
nonnegative, this proves~$G\succeq m(z)$ before substitution.

Now iterate~$X=2TG(z,X)$ starting at zero. The matrix~$T$ is linear in~$t$, so each
substitution fixes one more total degree in~$t$, and all coefficients stay
nonnegative. This iteration is valid even though~$X_a|_{z=0}=2t_a$ for~$1\le a\le N$.
Substituting this solution preserves the previous inequalities. In
particular~$u=m(q)^\trp X\succeq X_0=2\sum_{i\ge1}t_iG_i\succeq2\sum_{i\ge1}t_i
m_i(z)$. Finally~$C(q)X\succeq0$ gives the upper bound by~\eqref{e:fixed}.
\end{proof}

\begin{lemma}\label{l:square}
In independent variables~$q,t$ one has~$\cM(q)\succeq\sum_{i\ge1} i\,t_i m_i(q)$.
\end{lemma}
\begin{proof}
Reverse the cyclic order and exchange the two indices in each pair,
sending~$(k_i,\ell_i)$ to~$(\ell_{r+1-i},k_{r+1-i})$. The domain in~\eqref{e:M} and
the product of the weights are invariant. The factors of~$Y$ are permuted, since the
new sums are of the form~$\ell_j+k_{j+1}$. Averaging the two numerators
replaces~$R(R+(-1)^rP)$ by
\begin{equation*}
\tfrac12\big(R+(-1)^rP\big)^2\,.
\end{equation*}
This includes pairs with a zero index. All terms are now nonnegative. At length one
the two pairs~$(0,i)$ and~$(i,0)$ together give~$i\,t_i m_i(q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pos}]
For a projective K3 surface use~\eqref{e:log}. By Lemma~\ref{l:mono}, the
series~$b^\trp X$ is nonnegative with zero constant term, so that
\begin{align*}
-u-2\log V&\succeq -u+2b^\trp X
=-X_0+\sum_{i\ge1}(2i-1)m_i(q)X_i\\
&\succeq-2\sum_{i\ge1}t_i m_i(q)\,.
\end{align*}
Since~$q$ has nonnegative coefficients, Lemma~\ref{l:square} survives substitution.
We conclude that
\begin{equation}\label{e:bound}
\log\Z_S(-z;t)\succeq \sum_{i\ge1}(24i-2)t_i\,\frac{z^i}{i!^2}\exp(iu)\,.
\end{equation}
For any monomial in~\eqref{e:logpos} choose~$i$ with~$d_i>0$ and remove one copy
of~$z^i t_i$. Put~$e_j=d_j-\delta_{ij}$, with~$\delta_{ij}=1$ for~$i=j$ and zero
otherwise. Lemma~\ref{l:mono} gives the explicit estimate
\begin{equation*}
\left[z^{n-i}\prod_{j\ge1}t_j^{e_j}\right]\exp(iu)
\ \ge\ \prod_{j\ge1}\frac{(2i)^{e_j}}{e_j!\,(j!)^{2e_j}}>0\,.
\end{equation*}
The product equals one when no parts remain. The prefactor~$(24i-2)/(i!)^2$
in~\eqref{e:bound} is positive. This proves strict positivity.

For the other projective surfaces in the theorem, equation~\eqref{e:globalK}
multiplies the K3 logarithm by~$e(S)/24>0$. The deformation argument in
Theorem~\ref{th:O} gives the analytic K3 case. Exponentiating preserves strict
positivity of the indicated coefficients, since every term in the logarithm has the
weight prescribed by~\eqref{e:Z}. Restoring the factorials gives~\eqref{e:sign} for
the Hilbert schemes, and deformation invariance gives the result throughout their
deformation types.
\end{proof}

\subsection{Generalized Kummer varieties and the exceptional examples}
For~$j\ge1$ and an abelian surface~$A$, Oberdieck, Song and Voisin
prove~\eqref{e:sign} in half-dimension~$j$
for~$Y_{j+1}=\operatorname{Kum}_j(A)$~\cite[Proposition 4.7]{OSV}. Their cobordism
expression for O'Grady's tenfold~\cite[p.~1744, after Question 5.12]{OSV} has
positive coefficients on products of such varieties, including~$25/168$
on~$\operatorname{Kum}_5(A)$. Each signed character number is linear on rational
complex cobordism. On a product the tangent bundle splits into pullbacks. Expanding
the characters by additivity, every nonzero integrated term assigns top degree to
each factor, so the factors' signs multiply to~$(-1)^n$. The single
factor~$\operatorname{Kum}_5(A)$ guarantees strict positivity for every partition.

For O'Grady's sixfold~$X$ the same cobordism expansion has a negative coefficient.
Instead use~\cite[Corollary 6.8]{MRS},
\begin{equation*}
\int_X(c_2^3,c_2c_4,c_6)=(30720,7680,1920)\,,
\end{equation*}
where all classes refer to~$TX$ and integration is componentwise. With opposite Chern
roots~$\pm x_i$, the classes~$c_{2j}$ are the elementary symmetric functions
of~$-x_i^2$. Thus~$-\ch_2=c_2$, $\ch_4=(c_2^2-2c_4)/12$
and~$-\ch_6=(c_2^3-3c_2c_4+3c_6)/360$. This gives
\begin{equation*}
-\int_X(\ch_2^3,\ch_2\ch_4,\ch_6)=(30720,1280,112/3)\,.
\end{equation*}

\section{Odd characters and orthogonal polynomials}\label{sec:odd}
For two odd characters, Lemma~\ref{l:odd} selects the leading power of~$\hh$ in the
local logarithm. We need the gradient at zero sources and only the even block of the
Hessian there. The factors~$1/(a+b+1)$ in the resulting sum are moments of Lebesgue
measure on~$[0,1]$. We use the inner product~$\langle f,g\rangle=\int_0^1
f(x)g(x)\,\dd x$ on~$\mathbb R[x]$.

\begin{proof}[Proof of Theorem~\ref{th:wz}]
Use~\eqref{e:blocks} with~$t_0$ allowed and~$N\ge\max(i,j)$. At~$\tau=1$, $p=0$,
let~$v_*=\nabla F_0(0)$ and~$\mathsf H_*=\nabla^2 F_0(0)$, with~$z$ fixed.
For~$i\ge1$ in range set~$K_i=\partial K/\partial t_{i-1}$. At~$t=0$ the derivative
of~$\xi$ in this variable is~$K_i v_*$ by~\eqref{e:stat}. At general~$t$,
differentiating~\eqref{e:tree} and using~$\xi=K v$ yields
\begin{equation*}
\frac{\partial U_0}{\partial t_{i-1}}=\frac12 v^\trp K_i v,\qquad
\left.\frac{\partial^2 U_0}{\partial t_{i-1}\partial t_{j-1}}\right|_{t=0}
=(K_i v_*)^\trp \mathsf H_*(K_j v_*)\,.
\end{equation*}
Indeed, $\partial_{t_{i-1}}\xi=K_i v+K\partial_{t_{i-1}}v$ cancels the terms
involving the derivative of~$v$ in the first identity. Differentiating once more and
using~$\partial_{t_{j-1}}v|_{t=0}=\mathsf H_*K_jv_*$ gives the second. The
empty-partition term in~\eqref{e:link} is linear and has zero second derivative.

By Proposition~\ref{p:transport} the even part of~$v_*$ has entries~$m_a(z)$ and the
odd part vanishes. The even block of~$K_i$ has entry two exactly where the row and
column indices sum to~$i$, and zero elsewhere. Thus~$K_i v_*$ has even
entries~$2m_{i-a}(z)$ for~$0\le a\le i$ and zero elsewhere. The zeroth row and column
of~$J$ vanish. The two factors of two cancel the denominator four
in~\eqref{e:oddlocal}. By~\eqref{e:oddlocal}, after replacing the positive row and
column indices of~$J$ by~$a+1,b+1$, we get
\begin{align}
(-1)^{i+j} B_{ij}
&=\sum_{a=0}^{i-1}\sum_{b=0}^{j-1}
\frac{1}{(i-1-a)!^2(j-1-b)!^2 a!^2 b!^2(a+b+1)}
=\int_0^1 f_i(x) f_j(x)\,\dd x\,.\label{e:gram}
\end{align}
Here~$f_i$ is as in~\eqref{e:poly}. Each term has
degree~$(i-1-a)+(j-1-b)+(a+b+1)=i+j-1$ in~$z$ before extraction. This proves the Gram
identity even when one index is one. Since~$\deg f_i=i-1$, the signed polynomials are
linearly independent and their finite Gram matrices are positive definite.

To find the triangular factor use the shifted Legendre polynomials
\begin{equation*}
R_k(x)=\frac1{k!}\frac{\dd^k}{\dd x^k}\big(x^k(x-1)^k\big),\qquad k\ge0\,.
\end{equation*}
For~$a\ge0$, integration by parts~$k$ times gives zero for~$a<k$, and otherwise
\begin{equation*}
\int_0^1 x^a R_k(x)\,\dd x=\binom ak\int_0^1 x^a(1-x)^k\,\dd x
=\frac{a!^2}{(a-k)!(a+k+1)!}\,.
\end{equation*}
All boundary terms vanish by the endpoint zeros of order~$k$ and the last evaluation
follows by repeated integration by parts. Since~$R_k$ has leading
coefficient~$\binom{2k}{k}$ and is orthogonal to lower degrees,
\begin{equation*}
\langle R_k,R_k\rangle=\binom{2k}{k}\langle x^k,R_k\rangle
=\binom{2k}{k}\frac{(k!)^2}{(2k+1)!}=\frac1{2k+1}\,.
\end{equation*}
Hence the polynomials~$(-1)^k\sqrt{2k+1}\,R_k$, $0\le k<m$, form an orthonormal basis
of the polynomials of degree less than~$m$.

Put~$n=i-1$ and~$k=j-1\le n$. Multiplying the projection by two factorials and
setting~$r=a-k$ gives
\begin{align*}
(n-k)!(n+k+1)!\int_0^1 f_i(x) R_k(x)\,\dd x
&=\sum_{r=0}^{n-k}\binom{n-k}{r}\binom{n+k+1}{n-k-r}\\
&=\binom{2n+1}{n-k}\,.
\end{align*}
The last sum extracts~$[x^{n-k}](1+x)^{2n+1}$. Dividing by the factorials gives
\begin{equation*}
\left\langle(-1)^n f_i,(-1)^k\sqrt{2k+1}\,R_k\right\rangle
=\frac{(-1)^{n+k}\sqrt{2k+1}}{(2n+1)!}\binom{2n+1}{n-k}^{\!2}
=L_{ij}\,.
\end{equation*} Higher projections vanish, and the diagonal is positive. Taking inner
products gives the claimed Cholesky factorization.
\end{proof}

For example, $f_1=1$ and~$f_2=1+x$ give~$B_{11}=1$, $B_{12}=-3/2$ and~$B_{22}=7/3$.
In particular~$B_{22}-(3/2)^2=1/12=L_{22}^2$. With~$x_j$ marking~$\ch_j$, these agree
with the coefficients of~$x_1^2,x_1 x_3,x_3^2$ in the exponent of~\cite[Corollary
5.1, p.~36]{WZ}, after multiplying the square coefficients by two and removing the
surface and degree factors.

\section{Odd characters and generalized Kummer varieties}\label{sec:kum}
\subsection{Two odd insertions}
There is a geometric interpretation of the matrix in Theorem~\ref{th:wz}. Lowering
both odd indices by one decreases the total complex codimension by two. The resulting
even characters can be integrated on the zero fiber of the summation map on a Hilbert
scheme of an abelian surface.

For the varieties~$Y_n=\operatorname{Kum}_{n-1}(A)$ of Corollary~\ref{c:kumseries},
set~$E_n=TY_n\oplus\mathcal O_{Y_n}^{\oplus2}$. Thus~$Y_n$ is~$A^{[[n]]}$
in~\cite[Definition 1]{Nie}. The two trivial summands give~$\ch_0(E_n)=2n$ and leave
all higher characters unchanged.

We use~$Z_S(Q;y)$ from Section~\ref{sec:local} for a smooth projective complex
surface~$S$. Write~$D=Q\partial_Q$, $\Delta_0=2D$ and~$\Delta_a=\partial_{y_{2a}}$
for~$a\ge1$. Inserting the rank amounts to replacing~$Q$ by~$Q\exp(2u)$ and
differentiating at~$u=0$, also after taking the logarithm. For~$i,j\ge1$ and a
possibly empty list~$\mathbf k=(k_1,\ldots,k_r)$ of nonnegative integers,
put~$n=i+j-1+\sum_{\nu=1}^r k_\nu$. Define the connected integral by
\begin{equation}\label{e:connected}
C^S_{ij}(\mathbf k)=[Q^n]\left.
\partial_{y_{2i-1}}\partial_{y_{2j-1}}
\Delta_{k_1}\cdots\Delta_{k_r}\log Z_S(Q;y)\right|_{y=0}\,.
\end{equation}
Using derivatives retains the multiplicities of repeated insertions.

\begin{cor}[Kummer formula for two odd characters]\label{c:kum}
For~$i,j\ge1$ and~$n=i+j-1$, the Wang--Zhou matrix has entries
\begin{equation}\label{e:kumB}
\boxed{\displaystyle B_{ij}=\frac{1}{4n^4}
\int_{Y_n}\ch_{2i-2}(E_n)\ch_{2j-2}(E_n)}\,.
\end{equation}
More generally, for~$n=i+j-1+\sum_{\nu=1}^r k_\nu$ one has
\begin{equation}\label{e:kumC}
C^S_{ij}(\mathbf k)=\frac{K_S^2}{4n^4}
\int_{Y_n}\ch_{2i-2}(E_n)\ch_{2j-2}(E_n)
\prod_{\nu=1}^r\ch_{2k_\nu}(E_n)\,.
\end{equation}
The coefficient of~$K_S^2$ in~\eqref{e:kumC} has sign~$(-1)^{n-1}$ and is nonzero.
\end{cor}

\begin{proof}
We first reduce the two odd characters to two copies of~$\ch_1$. Keeping the even
insertions in the proof of Lemma~\ref{l:odd} gives
\begin{equation}\label{e:kumlocal}
C^S_{ij}(\mathbf k)=\frac{(-1)^{n+1}K_S^2}{4}
[z^n\hh^{-2}]\left.\partial_{t_{i-1}}\partial_{t_{j-1}}
\partial_{t_{k_1}}\cdots\partial_{t_{k_r}}\Phi\right|_{t=0}\,.
\end{equation}
Indeed, at~$(x,y')=(\hh,-\hh+c)$ each odd insertion supplies a factor of~$c$ in every
product in the expansion of the local logarithm. To order~$c^2$ we may therefore
replace the odd insertions by~$cP_{i-1}/2$ and~$cP_{j-1}/2$ and evaluate every other
factor at~$c=0$. The two odd labels and all the even labels are distributed over the
factors by the product rule. Their multiplicities are unchanged even if several
labels have the same index after lowering. Comparing with~\eqref{e:locab}
and~\eqref{e:globab} gives~\eqref{e:kumlocal}. By~\eqref{e:phi} we
have~$\partial_{t_0}\Phi=2z\partial_z\Phi$. Applying~\eqref{e:kumlocal} twice at the
same degree~$n$ yields
\begin{equation}\label{e:reduce11}
C^S_{11}(i-1,j-1,\mathbf k)=(2n)^2 C^S_{ij}(\mathbf k)\,.
\end{equation}
Here the list on the left starts with~$i-1,j-1$ and continues with~$\mathbf k$.

Suppose first that~$K_S^2\ne0$. Use the complex genus with characteristic series
\begin{equation*}
f(w)=\exp\left(\sum_{a\ge1}t_a\frac{w^{2a}}{(2a)!}\right)
\end{equation*}
and denote by~$F(v)$ the specialization of~$\log Z_S$ at~$y_1=v$, $y_{2a}=t_a$
and~$y_{2a+1}=0$ for~$a\ge1$. Multiplying~$f(w)$ by~$\exp(vw)$
inserts~$\exp(v\ch_1)$. All specializations here are polynomial in each fixed degree
in~$Q$. By Nieper-Wi{\ss}kirchen's genus formula~\cite[Theorem 1, (20)]{Nie},
\begin{align}
\sum_{d\ge1}Q^d\int_{Y_d}\exp\left(\sum_{a\ge1}t_a\ch_{2a}(TY_d)\right)
&=\frac{D^2}{K_S^2}\big(F(1)+F(-1)-2F(0)\big)\notag\\
&=\frac{D^2}{K_S^2}F''(0)\,.\label{e:nie}
\end{align}
For each power of~$Q$, the identity in~\cite[(14)]{Nie} expresses the coefficient as
a polynomial of degree at most two in the integer twist~$v$. By polynomial
interpolation this holds for formal~$v$ as well, so the centered difference is
exactly~$F''(0)$. This derivative form also appears in~\cite[(23)--(26)]{NieEll}.
Wang and Zhou prove the degree bound for all odd variables together~\cite[Theorem
1.2]{WZ}.

For any list~$\mathbf a$ of nonnegative integers with~$\sum_\nu a_\nu=n-1$,
differentiate~\eqref{e:nie} once in~$t_{a_\nu}$ for each positive entry, set the
variables to zero and extract~$Q^n$. Each zero entry multiplies both sides by~$2n$.
Since~$D^2$ contributes~$n^2$, this gives
\begin{equation*}
C^S_{11}(\mathbf a)=\frac{K_S^2}{n^2}\int_{Y_n}\prod_\nu\ch_{2a_\nu}(E_n)\,.
\end{equation*}
Taking~$\mathbf a=(i-1,j-1,\mathbf k)$ and using~\eqref{e:reduce11}
proves~\eqref{e:kumC}. When~$K_S^2=0$ both sides vanish by~\eqref{e:kumlocal}. For
the empty list, dimension forces the first odd derivatives of~$Z_S$ at zero to
vanish, so~$C^S_{ij}(\varnothing)=K_S^2 B_{ij}$. Taking~$S=\PP^2$
gives~\eqref{e:kumB}.

After removing the rank factors the positive entries of~$\mathbf a$ form a partition
of~$n-1$. The sign follows from~\cite[Proposition 4.7]{OSV} for~$n>1$ and from
integration over a point for~$n=1$.
\end{proof}

\begin{example}\label{ex:kum}
Equation~\eqref{e:kumB} gives~$B_{11}=2^2/4=1$. Since~$c_1(TY_n)=0$, we
have~$\ch_2(TY_n)=-c_2(TY_n)$. For~$n=2$, the value~$\int_{Y_2}c_2(TY_2)=24$
in~\cite[Appendix A]{Nie} gives~$\int_{Y_2}\ch_2(TY_2)=-24$.
Hence~$B_{12}=4(-24)/64=-3/2$, whereas two copies of~$\ch_1$ and one of~$\ch_2$
give~$C^S_{11}(1)=-6K_S^2$. Exponentiating the logarithm adds the product of the two
degree-one integrals, giving
\begin{equation*}
\int_{S^{[2]}}\ch_1(TS^{[2]})^2\ch_2(TS^{[2]})
=C^S_{11}(1)+K_S^2\int_S\ch_2(TS)\,.
\end{equation*}
For~$S=\PP^2$ we have~$K_S^2=9$ and~$\int_S\ch_2(TS)=9/2-3=3/2$. The connected
integral is~$-54$ and the ordinary one is~$-81/2$, in agreement with the
specialization of~\cite[(76)]{WZ}.

For~$n=3$ the table in~\cite[Appendix A]{Nie}
gives~$\int_{Y_3}\ch_2(TY_3)^2=\int_{Y_3}c_2(TY_3)^2=756$. This single number
recovers both~$B_{22}=756/(4\cdot3^4)=7/3$ and~$C^S_{11}(1,1)=84K_S^2$. The
coefficient of~$Q^3y_1^2y_2^2$ in~$\log Z_S$ is therefore~$84K_S^2/(2!2!)=21K_S^2$.
\end{example}

\subsection{The full Kummer series}
The Hilbert scheme formula~\eqref{e:log} involves a determinant from genus one. For
the Kummer series it suffices to differentiate the genus-zero term once with respect
to the rank variable.

\begin{proof}[Proof of Corollary~\ref{c:kumseries}]
Retain~$t_0$ for the moment and write~$t=(t_1,t_2,\ldots)$. At~$\tau=1$, $p=0$ put
\begin{equation*}
\mathcal U(z,t_0;t)=U_0(1,0)=[\hh^{-2}]\Phi(z,(t_0,t);\hh)\,.
\end{equation*}
Indeed, each term~$\epsilon^{-1}D_k(\varnothing)$ in~\eqref{e:link} is a constant
multiple of~$\hh^{2k}$ by~\eqref{e:obs} and~\eqref{e:quad}. Since~$P_0=2|\lambda|$
in~\eqref{e:phi}, the variable~$t_0$ occurs only through~$z\exp(2t_0)$. In
particular,
\begin{equation}\label{e:rankU}
\partial_{t_0}\mathcal U=2D_z\mathcal U\,.
\end{equation}

Take~$S=\PP^2$ and use the twist~$F(v)$ from the proof of Corollary~\ref{c:kum}.
Setting~$i=j=1$ in~\eqref{e:kumlocal} and summing over the even insertions gives
\begin{equation*}
\frac{[Q^n]F''(0)}{K_S^2}
=\frac{(-1)^{n-1}}{4}[z^n]\left.\partial_{t_0}^2\mathcal U\right|_{t_0=0}
=(-1)^{n-1}n^2[z^n]\mathcal U(z,0;t)\,.
\end{equation*}
For the first equality, observe that both sides have weight~$n-1$
for~$\operatorname{wt}(t_a)=a$. On the left this follows from dimension, and on the
right from the factor~$\hh^{2a}$ in~$P_a$ and~$\hh^{-2n}$ in degree~$n$. For each
monomial~$\prod_a t_a^{d_a}$, take~$d_a$ copies of the index~$a$
in~\eqref{e:kumlocal} and divide by~$\prod_a d_a!$. The second equality follows
from~\eqref{e:rankU}. The operator~$D^2$ in~\eqref{e:nie} supplies a further factor
of~$n^2$. Thus the left side of~\eqref{e:kumseries} is~$D_z^4\mathcal U(z,0;t)$,
including the term for~$Y_1$.

On the other hand, differentiating~\eqref{e:tree} as in Section~\ref{sec:odd} gives
\begin{equation*}
\partial_{t_0}\mathcal U
=\tfrac12 v^\trp(\partial_{t_0}K)v=2v_0v_1=2v_1\,.
\end{equation*}
In~\eqref{e:blocks} only the entries~$(0,1)$ and~$(1,0)$ of the even block of~$K$
contain~$t_0$, both with coefficient two. Here~$v_a$ denotes the component indexed
by~$s_a$, so~$v_0=1$ by~\eqref{e:transport}. Comparing with~\eqref{e:rankU} and now
setting~$t_0=0$ gives~$D_z\mathcal U(z,0;t)=v_1|_{t_0=0}=G_1(z;t)$. Indeed,
eliminating~$X$ from~\eqref{e:fixed} gives~$G=m-2CTG$, precisely~\eqref{e:grec}
by~\eqref{e:m}, and~\eqref{e:chain} gives~$z=q\exp(2\cL(q))$. The truncation~$N\ge n$
suffices through degree~$n$. This proves~\eqref{e:kumseries}, with~$D_z$ acting after
substitution of~$q(z)$.

For the coefficient formula, Lagrange inversion gives
\begin{equation*}
n[z^n]G_1(z;t)
=\operatorname*{Res}_{q=0}z(q)^{-n}g_1'(q;t)\,\dd q
=[q^n]\left(\exp(-2n\cL(q))\,D_qg_1(q;t)\right)\,.
\end{equation*}
Here the prime denotes differentiation in~$q$. The first equality follows by
substituting~$z=z(q)$ in the formal residue of~$z^{-n}\dd G_1$. Indeed, the
coefficient of~$q^{-1}\dd q$ vanishes on exact differentials, and~$\dd z/z=\dd
q/q+2\dd\cL$. Multiplying by~$n^2$ proves~\eqref{e:kumlag}.
\end{proof}

\begin{example}\label{ex:kumexp}
From~\eqref{e:grec} and the expansion of~$\cL$ in Example~\ref{ex:two} we get
\begin{align*}
g_1(q;t)&=q-q^2t_1-\tfrac43q^3t_2+O(q^4)\,,\\
q(z)&=z+4z^2t_1+z^3(22t_1^2+3t_2)+O(z^4)\,.
\end{align*}
Consequently
\begin{equation*}
D_z^3 G_1(z;t)=z+24t_1z^2+(378t_1^2+45t_2)z^3+O(z^4)\,.
\end{equation*}
The coefficient of~$z^3t_1^2$ gives~$2!\cdot378=756$, as in Example~\ref{ex:kum}.
\end{example}

The linear terms recover the top Chern character in every dimension. For~$k\ge1$,
differentiating~$X=2TG$ at~$t=0$ gives~$[t_k]X_b=2m_{k-b}(z)$ for~$0\le b\le k$ and
zero otherwise. At fixed~$z$ the derivative of~$G_1$ in~$X_b$ is~$J_{1,b+1}$ by
Proposition~\ref{p:transport}. Since~$q=z$ at~$t=0$, we find
\begin{equation*}
[t_k]G_1(z;t)=2z^{k+1}\sum_{b=0}^k\frac{1}{(b+1)b!^2(k-b)!^2}
=\frac{2z^{k+1}}{(k+1)k!^2}\binom{2k+1}{k}\,.
\end{equation*}
The last equality uses~$\sum_b\binom{k+1}{b+1}\binom{k}{k-b}=\binom{2k+1}{k+1}$.
Applying~$D_z^3$ and restoring the sign gives the formula of Oberdieck, Song and
Voisin~\cite[Theorem 4.2]{OSV},
\begin{equation*}
\int_{Y_{k+1}}\ch_{2k}(TY_{k+1})=(-1)^k\frac{(2k+2)!}{(k!)^4}\,.
\end{equation*}

Finally, the same specialization of the local logarithm gives the Euler numbers of
both families. Write~$e(X)=\int_X c_{\dim X}(TX)$ for a compact complex manifold~$X$.
Put~$t_0=0$ and~$t_a=-(2a-1)!$ for~$a\ge1$. Indeed, for a self-dual bundle~$E$,
expanding~$\sum_\nu\log(1+\alpha_\nu)$ gives
\begin{equation*}
c(E)=\exp\left(-\sum_{a\ge1}(2a-1)!\,\ch_{2a}(E)\right)\,.
\end{equation*}
In~\eqref{e:phi} the paired weights~$\pm\hh h_s$ now give the factor~$1-\hh^2h_s^2$
for each box~$s$. The specialization is well defined since this product is finite for
each partition. Wang and Zhou's identity~\cite[Lemma 6.1, (81)]{WZ} with~$x=1$,
$(w_1,w_2)=(\hh,-\hh)$ and counting variable~$-z$ yields
\begin{equation*}
\Phi=(1-\hh^{-2})\sum_{n\ge1}\frac{s(n)}{n}(-z)^n,\qquad
s(n)=\sum_{d\mid n}d\,.
\end{equation*}
The constant term in~$\hh$ gives the K3 logarithm after multiplication by~$24$ as
in~\eqref{e:globalK}. The coefficient of~$\hh^{-2}$ gives~$\mathcal U(z,0;t)$, to
which we apply~$D_z^4$. Thus for a K3 surface~$S$ and an abelian surface~$A$ we
obtain
\begin{equation*}
\sum_{n\ge0}e(S^{[n]})Q^n=\prod_{d\ge1}(1-Q^d)^{-24},
\qquad
e(Y_n)=n^3s(n)\quad(n\ge1)\,.
\end{equation*}
The first equality uses~$-\sum_{d\ge1}\log(1-Q^d)=\sum_{n\ge1}s(n)Q^n/n$. The second
agrees with the limit at~$y=1$ of the G\"ottsche--Soergel formula in~\cite[Corollary
1, (36)]{NieEll}.

\section{Cobordism coordinates and the first failure of positivity}\label{sec:pair}
The two-insertion integrals on~$H_n$ and~$K_n$ involve a common finite sum. To find
the coordinate in~\eqref{e:basis} we can eliminate this sum without evaluating it. We
first determine the two integrals in terms of binomial averages and then use two
shifts of the summation indices.

\subsection{Two integrals with the same weights}
Fix~$i,j\ge1$ and put~$n=i+j$, $N=n+1$, $p=ij$ and~$\delta=i-j$. For~$r\ge1$ put
\begin{equation*}
 A_r=\frac{\binom{2r}{r}}{r!^2},\qquad
 \kappa_r=(2r+1)(2r+2),\qquad
 L_r=2(n-1)+\frac{12r}{2r-1}\,.
\end{equation*}
Use the notation
\begin{equation*}
 h_{ij}=\int_{H_n}\ch_{2i}\ch_{2j},\qquad
 k_{ij}=\int_{K_n}\ch_{2i}\ch_{2j},\qquad
 k_r=\int_{K_r}\ch_{2r}=(-1)^r A_r\kappa_r\,.
\end{equation*}
The last evaluation and~$\int_{H_n}\ch_{2n}=k_n/(2n-1)$ are~\cite[Theorems 4.1 and
4.2]{OSV}. Since the top Chern character integrates to zero on a product of two or
more positive-dimensional factors, $\beta_{(n)}=1/(2n-1)$. Applying the two-character
integral to~\eqref{e:basis} yields
\begin{equation}\label{e:coord}
 (1+\delta_{ij})\beta_{(i,j)}
 =\frac{h_{ij}-k_{ij}/(2n-1)}{k_i k_j}\,.
\end{equation}
Indeed, additivity assigns each insertion to one factor. For two factors both must
receive an insertion of their top degree, and there are two assignments when~$i=j$.

Let~$a,b$ be independent random integers with probabilities
\begin{equation*}
 \Pr(a=r)=\frac{\binom ir^2}{\binom{2i}i}\quad(0\le r\le i),\qquad
 \Pr(b=r)=\frac{\binom jr^2}{\binom{2j}j}\quad(0\le r\le j).
\end{equation*}
Write~$\E$ for expectation and put
\begin{equation*}
 x=i-a,\quad y=j-b,\quad s=a+b,\quad v=x+y,\quad
 w=x-y,\quad T=s+1=N-v\,.
\end{equation*}
In the averages below a ratio with denominator~$s$ or~$sv$ is defined to be zero when
the denominator vanishes. Put
\begin{equation*}
 R=\E\frac1T,\qquad U=\E\frac{ab}{s},\qquad Z=\E\frac{x^2 y^2}{T}.
\end{equation*}
By Corollary~\ref{c:kum}, $k_{ij}=4N^4 B_{i+1,j+1}$. The Gram formula~\eqref{e:gram} gives
\begin{equation}\label{e:pairK}
 \frac{(-1)^n k_{ij}}{A_iA_j}=4N^4R\,,
\end{equation}
since~$f_{i+1}(u)=A_i\E(u^a)$ and~$f_{j+1}(u)=A_j\E(u^b)$. Expanding the same inner
product in shifted Legendre polynomials gives the sum in~\cite[Remark 4.8]{OSV}.

For the K3 integral, in the residue extracting~$[z^n]$ substitute~$z=q\exp(2\cL)$.
The derivative in~\eqref{e:O} cancels the differential of the substitution,
giving~\cite[(1.1)]{O}
\begin{equation}\label{e:coeffH}
 [z^n]\Z_S(-z;t)=[q^n]\exp\big(-2(n-1)\cL(q)+24\cM(q)\big).
\end{equation}
Take~$\partial_{t_i}\partial_{t_j}$ at zero, including on the diagonal. Only lengths
one and two of~\eqref{e:L} and~\eqref{e:M} enter. For a random integer~$a$ as above
the mean and variance are~$i/2$ and~$i^2/(4(2i-1))$. Indeed~$a$ counts the marked
elements in a uniform sample of size~$i$ drawn without replacement from~$2i$ elements
of which~$i$ are marked. Hence~$\E[a(2a-i)]/i=i/(2(2i-1))$. The length-one
coefficients of~$t_i$ in~$\cL$ and~$\cM$ are therefore~$-A_iq^i$ and~$A_iq^i
i/(2(2i-1))$. The two first derivatives of the exponent contribute~$A_i A_j q^n L_i
L_j$.

For length two, assign the indices~$i,j$ to the two factors by taking
$(k_1,\ell_1,k_2,\ell_2)=(a,b,y,x)$. After division by~$A_i A_j q^n$, the two
assignments give~$4U$ for the second derivative of~$\cL$. In~$\cM$ their numerators
are~$bx(bx+ay)$ and~$ay(bx+ay)$ with common denominator~$sv$. This gives
\begin{equation*}
 \frac{(-1)^n h_{ij}}{A_iA_j}
 =L_iL_j-8(n-1)U+24\E\frac{(ay+bx)^2}{sv}.
\end{equation*}
Since~$s+v=n$, simultaneous complementation~$(a,b)\leftrightarrow(x,y)$ changes the
last expectation into~$\frac2n\E[(ay+bx)^2/s]$. Use
\begin{align*}
 (ay+bx)^2&=2a^2y^2+2b^2x^2-(ja-ib)^2,\\
 (ja-ib)^2&=s(j^2a+i^2b)-n^2ab.
\end{align*}
The identity~$a^2\binom ia^2=(i-a+1)^2\binom i{a-1}^2$ shifts~$a$ down by one in the
first of the two square terms. Shifting~$b$ in the second gives the same average,
so~$\E(a^2y^2/s)=\E(b^2x^2/s)=Z$. We obtain
\begin{equation}\label{e:pairH}
 \frac{(-1)^n h_{ij}}{A_iA_j}
 =L_iL_j-24p+(40n+8)U+\frac{192}{n}Z\,.
\end{equation}

\subsection{Eliminating the common sum}
Define
\begin{equation*}
 X=\E\frac{w^2}{T},\qquad Y=\E\frac{w^4}{T},\qquad
 P=\E\frac{v^2}{T}=N^2 R-\frac{3n+2}{2}.
\end{equation*}
Here and below~$X,Y$ denote scalar averages. Since~$vw=x^2-y^2$, the same shifts as
above give, for every polynomial~$f$,
\begin{equation}\label{e:shift}
 \E\frac{vw f(w)}{T}
 =\E\frac{a^2 f(w+1)-b^2 f(w-1)}s\,.
\end{equation}
The end terms vanish through the square factors. Taking~$f(w)=w$,
using~$a-b=\delta-w$ and~$\E[(a^2+b^2)/s]=(P+X)/2$, gives
\begin{equation}\label{e:shifta}
 (2n+1)X=P+\delta^2,\qquad
 4U=n-P-X=n+\delta^2-2NX\,.
\end{equation}
For~$f(w)=w^3$ the right side of~\eqref{e:shift} is
\begin{equation*}
 \E\big[(\delta-w)(w^3+3w)\big]
 +\E\frac{(a^2+b^2)(3w^2+1)}s\,.
\end{equation*}
Shifting the second expectation back gives
$\E[((v^2+w^2)(3w^2+4)/2-6vw^2)/T]$.
Writing~$D_r=\E(w^r)$ and substituting~$v=N-T$ and~\eqref{e:shifta}, we find
\begin{equation}\label{e:shiftb}
 (2n-1)Y=N(3N-4)X+2\delta D_3-\delta^2+(6-3N)D_2-3\E(vw^2).
\end{equation}
Since~$4xy=v^2-w^2$, polynomial division gives
\begin{equation*}
 16Z=N^2P-N\E(v^2)-\E(v^3)-2N^2X+2ND_2+2\E(vw^2)+Y.
\end{equation*}
To make the cancellation explicit put~$v_r=r^2/(4(2r-1))$, $V=v_i+v_j$
and~$W=v_i-v_j$. By independence and symmetry about the means,
\begin{align*}
 \E(v^2)&=n^2/4+V,& \E(v^3)&=n^3/8+3nV/2,\\
 D_2&=\delta^2/4+V,& D_3&=\delta^3/8+3\delta V/2,\qquad
 \E(vw^2)=nD_2/2+\delta W.
\end{align*}
Substitute these moments and~\eqref{e:shifta}--\eqref{e:shiftb} into~$16(2n-1)Z$. The
variance terms combine to
\begin{equation*}
 \big((n-1)(n-2)+3\delta^2\big)V+(4n-5)\delta W
 =\frac{n^2(2n-1)-(7n-2)p}{2}
\end{equation*}
by the definition of~$v_r$. Collecting terms using~$\delta^2=n^2-4p$ gives
\begin{equation}\label{e:pairZ}
 16(2n-1)Z=4Nn^3 X+\frac{\delta^4-(8n+6)n^2\delta^2-3n^4}{4}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:pair}]
In~$(2n-1)$ times~\eqref{e:pairH} minus~\eqref{e:pairK}, eliminate~$U,Z$
and~$N^2R=P+(3n+2)/2$ by~\eqref{e:shifta} and~\eqref{e:pairZ}. The coefficient of~$X$
is
\begin{equation*}
 -(2n-1)(20n+4)N+48Nn^2-4N^2(2n+1)=0\,.
\end{equation*}
The remaining terms give
\begin{equation*}
 \frac{(-1)^n}{A_iA_j}\left(h_{ij}-\frac{k_{ij}}{2n-1}\right)
 =L_iL_j+\frac{48p^2/n+(16-8n)p-4N^2(2n+1)}{2n-1}.
\end{equation*}
Inserting~$L_iL_j=4(n+2)^2+12(2n^2+2n-1)/(4p-2n+1)$ and
$\kappa_i\kappa_j=4(p+n+1)(4p+2n+1)$ into~\eqref{e:coord} gives~\eqref{e:pair}.

For fixed~$i$ the cubic coefficient of the numerator in~$j$ is~$4-2i$. For~$j>4$,
\begin{equation*}
 \beta_{(4,j)}=-\frac{2(2j^3-73j^2+25j-140)}
 {35(j+1)(j+4)(2j-1)(2j+7)}\,,
\end{equation*}
which is negative for~$j\ge37$, starting with~$\beta_{(4,37)}=-718/53739315$.
Completing the square in the numerator of~\eqref{e:pair} gives
\begin{equation*}
 12\left(p-\frac{n(n+4)}{12}\right)^2+
 \frac n{12}\big(n^2(40-n)+8n-24\big).
\end{equation*}
This is strictly positive for~$2\le n\le40$.
\end{proof}

\subsection{The first failure of positivity}\label{sec:first}
At length two the signs follow from a rational function. To determine the first
negative coordinate without a length restriction, we use a finite triangular
calculation. The same input will give a range of positivity for ordinary Chern
classes in Section~\ref{sec:fuj}.

\begin{prop}\label{p:first}
All coefficients in~\eqref{e:basis} are strictly positive for~$1\le n\le11$.
For~$n=12$ the only negative coefficients are
\begin{equation*}
\begin{aligned}
 \beta_{(3,1^9)}&=-\frac{71402173}{848109854592000},&
 \beta_{(2^2,1^8)}&=-\frac{4179740729}{17981559897840000},\\
 \beta_{(2^4,1^4)}&=-\frac{396695109509}{394470470258865000},&
 \beta_{(2^6)}&=-\frac{55399}{198326028285}.
\end{aligned}
\end{equation*}
The other~$73$ coefficients are strictly positive.
\end{prop}

\begin{proof}
For a compact complex manifold~$X$ and a partition~$\mu$, put
\begin{equation*}
 \varphi_t(X)=\int_X\exp\left(\sum_{a\ge1}t_a\ch_{2a}(TX)\right),
 \qquad t^\mu=\prod_i t_{\mu_i}.
\end{equation*}
The genus~$\varphi_t$ is multiplicative by additivity of the Chern character. Define
\begin{equation*}
 F_m=\varphi_t(H_m),\qquad J_m=\varphi_t(K_m),\qquad
 R_{\lambda\mu}=[t^\mu]\prod_{i=1}^{\ell(\lambda)}J_{\lambda_i}.
\end{equation*}
Then~$R_{\lambda\mu}$ vanishes unless~$\mu$ refines~$\lambda$, since each factor has
weight~$\lambda_i$. If their lengths coincide, the only possible nonzero entry
is~$R_{\lambda\lambda}=\prod_i k_{\lambda_i}\ne0$, with~$k_a$ as in
Section~\ref{sec:pair}. The only way to obtain this term is to take the linear term
from each factor, even when parts repeat. Applying~$\varphi_t$ to~\eqref{e:basis}
gives the recursion
\begin{equation}\label{e:triangular}
 \beta_\mu=\frac{[t^\mu]F_n-
 \sum_{\lambda\vdash n,\,\ell(\lambda)<\ell(\mu)}
 \beta_\lambda R_{\lambda\mu}}{\prod_i k_{\mu_i}}\,.
\end{equation}

Here are the exact arithmetic steps, including the three additional weights used
below. For~$1\le m\le15$ compute
\begin{align*}
 F_m&=(-1)^m[q^m]\exp\big(-2(m-1)\cL+24\cM\big),\\
 J_m&=(-1)^m(m+1)^2[q^{m+1}]\exp\big(-2(m+1)\cL\big)D_qg_1
\end{align*}
by~\eqref{e:coeffH} and~\eqref{e:kumlag}. Use~\eqref{e:L}, \eqref{e:M}
and~\eqref{e:grec} through degree~$15$ for~$\cL,\cM$ and degree~$16$ for~$g_1$. The
latter starts in degree one. For each exponential~$\exp(f)=\sum_{d\ge0}e_d q^d$
with~$f(0)=0$ use
\begin{equation}\label{e:expstep}
 e_0=1,\qquad e_d=\frac1d\sum_{a=1}^d a([q^a]f)e_{d-a}\quad(d\ge1).
\end{equation}
Represent monomials by nonincreasing lists of parts, multiplying by concatenation and
sorting. For each~$n$, start with~$F_n$ as residual. Visit each partition~$\mu$ in
increasing order of length, divide its residual coefficient by~$\prod_i k_{\mu_i}$,
and subtract this quotient times~$\prod_i J_{\mu_i}$ from the residual. This
is~\eqref{e:triangular}. The sign counts are
\begin{equation}\label{e:counts}
\begin{array}{c|rrrrrrrrrrrrrrr}
 n&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15\\ \hline
 \beta>0&1&2&3&5&7&11&15&22&30&42&56&73&89&108&136\\
 \beta<0&0&0&0&0&0&0&0&0&0&0&0&4&12&27&40
\end{array}
\end{equation}
There are no zero entries. The four negative quotients at~$n=12$ are those displayed
in the statement. As checks, the final residual vanishes in every weight, the
length-one and length-two coefficients agree with Section~\ref{sec:pair},
and~$\sum_{\lambda\vdash n}\beta_\lambda\prod_i(\lambda_i+1)=n+1$ in each row.
\end{proof}

\smallskip
\noindent\textit{A direct check of a single coordinate.}
One can isolate~$\beta_{(2^6)}$ without solving the full system. Set~$t_{2j}=b_j$
for~$1\le j\le6$ and all other parameters to zero. Write~$\varphi$ for the
specialization. It vanishes in odd half-dimension by weight. Starting with~$b_1=1$,
choose~$b_j$ to make~$\varphi(K_{2j})=0$ for~$2\le j\le6$. This determines each~$b_j$
uniquely since its coefficient is~$k_{2j}\ne0$ and all other terms involve only
earlier parameters.

Working modulo~$q^{14}$ in the same recurrences gives
\begin{equation*}
\begin{array}{lll}
 b_1=1,& b_2=-660/7,& b_3=11025600/143,\\[3pt]
 b_4=-397245168000/1547,&\multicolumn{2}{l}{b_5=780299536896000/323,}\\[3pt]
 \multicolumn{3}{l}{b_6=-22656580374421555200000/437437,}
\end{array}
\end{equation*}
and the two lists of values
\begin{align*}
 \big(\varphi(K_{2j})\big)_{j=1}^6&=(45,0,0,0,0,0),\\
 \big(\varphi(H_{2j})\big)_{j=1}^6&=\left(15,\frac{675}7,\frac{30375}{77},\frac{50625}{49},
 \frac{29919375}{10241},-\frac{42068615625}{18136811}\right).
\end{align*}
Only~$K_2^6$ survives on the right of~\eqref{e:basis} for~$n=12$. Hence
\begin{equation*}
 \beta_{(2,2,2,2,2,2)}=\frac{\varphi(H_{12})}{45^6}
 =-\frac{55399}{198326028285}\,.
\end{equation*}

\section{Fujiki constants of characteristic classes}\label{sec:fuj}
\subsection{Insertion of a class of degree two}
With~$\varphi_t$ as in Section~\ref{sec:first}, put
\begin{equation}\label{e:HB}
 \cH(z;t)=\Z_S(-z;t),\qquad
 \cB(z;t)=\sum_{m\ge0}\frac{(-1)^m z^{m+1}}{(m+1)^2}\varphi_t(K_m)
 =D_zG_1(z;t)\,.
\end{equation}
The last equality follows by dividing the coefficient of~$z^{m+1}$
in~\eqref{e:kumseries} by~$(m+1)^2$. Each insertion of a pair of degree-two classes
brings in a factor of~$\cB$.

\begin{prop}\label{p:fu}
Let~$P=\prod_{a\ge1}\ch_{2a}^{d_a}$, $k=\sum_a a d_a\le n$ and~$h=n-k$.
Write~$t^d=\prod_a t_a^{d_a}$ and~$d!=\prod_a d_a!$. For~$n\ge1$ we have
\begin{equation}\label{e:fujgen}
\begin{aligned}
 (-1)^k C_{H_n}(P)&=\frac{(2h)!\,d!}{2^h h!}
 [z^nt^d]\cH(z;t)\cB(z;t)^h,\\
 (-1)^k C_{K_n}(P)&=\frac{(2h)!\,d!(n+1)^2}{2^h(h+1)!}
 [z^{n+1}t^d]\cB(z;t)^{h+1}.
\end{aligned}
\end{equation}
The second formula excludes~$(n,k)=(1,0)$.
\end{prop}

\begin{proof}
On a projective representative choose an ample line bundle~$L$ on the underlying
surface with~$\ell=\int c_1(L)^2$. Write~$L_N$ for the pullback to the Hilbert scheme
of the descent of~$L^{\boxtimes N}$ to the symmetric product. Take~$\alpha=c_1(L_n)$
on~$H_n$ and~$\alpha=c_1(L_{n+1}|_{K_n})$ on~$K_n$. Then~$q_X(\alpha)=\ell$ for~$H_n$
and for~$K_n$ with~$n\ge2$ by~\cite[proofs of Theorem 4.2 and Proposition 4.3]{COT}.
For~$K_1$ we use only~$h=0$.

Write~$\varphi_t(X;u\alpha)$ for the integral defining~$\varphi_t(X)$ with the
additional factor~$\exp(u\alpha)$. Let~$\mathcal A(Q)$ be the coefficient of~$\ell$
in the logarithm of the Hilbert series with line bundle in~\cite[Proposition 3]{Nie}.
Its dependence on~$t$ is understood. Taking tensor powers of~$L$ gives polynomial
identities in~$u$ in each degree. Since the canonical class of either surface
vanishes and the tangent bundle of an abelian surface is trivial, the line bundle
formulas of~\cite[Propositions 3 and 5, (21)]{Nie} give
\begin{align*}
 \sum_{m\ge0}Q^m\varphi_t(H_m;u\alpha)
 &=\cH(-Q;t)\exp(u^2\ell\mathcal A(Q)),\\
 u^2\ell\sum_{m\ge0}Q^{m+1}\varphi_t(K_m;u\alpha)
 &=2D_Q^2\exp(u^2\ell\mathcal A(Q)),\qquad D_Q=Q\partial_Q.
\end{align*}
Here~$\alpha$ on each summand is induced as above. Taking~$[u^2]$ in the second
identity and using~$\mathcal A(0)=0$ gives~$2\mathcal A(-z)=-\cB(z;t)$, as
in~\cite[(25)--(26)]{NieEll}.

Take~$[Q^nt^du^{2h}]$ in the first identity and~$[Q^{n+1}t^du^{2h+2}]$ in the second.
Equation~\eqref{e:defFu} contributes~$C_X(P)\ell^h/((2h)!\,d!)$ on the left, with one
extra factor of~$\ell$ in the second case. The signs on passing to~$z=-Q$
are~$(-1)^{n+h}$ and~$(-1)^{n+1+h+1}$, both equal to~$(-1)^k$. This
proves~\eqref{e:fujgen}.
\end{proof}

By Theorem~\ref{th:pos} and~\cite[Proposition 4.7]{OSV}, $\cH$ and~$\cB$ have
nonnegative coefficients. In the first extraction take~$z^kt^d$ from~$\cH$ and~$z$
from each copy of~$\cB$. In the second take~$z^{k+1}t^d$ from one copy of~$\cB$
and~$z$ from the others. Each choice gives a strictly positive contribution,
proving~\eqref{e:FuSign} for the two series. These constants are deformation
invariant by parallel transport of the tangent classes and the quadratic form.

\subsection{The two exceptional types}
Let~$q_X^\vee=\sum_{r,s}q^{rs}e_r e_s\in H^4(X,\Q)$, where~$(q^{rs})$ is the inverse
matrix of the bilinear form associated to~$q_X$ in a basis~$(e_r)$ of~$H^2(X,\Q)$.
Put~$b=b_2(X)$. By~\cite[Proposition 2.4]{BS},
\begin{equation}\label{e:dual}
 \frac{C_X((q_X^\vee)^j)}{C_X((q_X^\vee)^{j-1})}
 =\frac{b+2n-2j}{2n-2j+1}\qquad(1\le j\le n).
\end{equation}
Since~$C_X(1)>0$ by evaluation on a K\"ahler class, all these constants are positive.

On the two O'Grady types each~$c_{2i}$ for~$1\le i\le n$ is a positive multiple
of~$(q_X^\vee)^i$ by~\cite[Propositions 4.1 and 4.2]{BS}. This proves positivity for
every product of even Chern classes on these types. For a character product~$P$ as in
Proposition~\ref{p:fu}, write~$(-1)^kP=\rho(q_X^\vee)^k$. Its integral
against~$c_2^{n-k}$ is strictly positive by Section~\ref{sec:pos},
since~$c_2=-\ch_2$. Equation~\eqref{e:dual} now gives~$\rho>0$ and
hence~\eqref{e:FuSign}.

\subsection{Reduction to top-degree Chern numbers}\label{sec:reduction}
To pass from characters to Chern classes, we give each factor of the desired product
its own variable. Fix~$\lambda=(\lambda_1,\ldots,\lambda_r)\vdash k$ with~$k\ge1$.
For~$\mathbf x=(x_1,\ldots,x_r)$ put~$\mathbf x^\lambda=\prod_i x_i^{\lambda_i}$ and
\begin{equation*}
 c(x)=\sum_{a\ge0}c_{2a}x^a,\qquad c_0=1,\qquad
 U=\sum_{m\ge0}\int_{H_m}\prod_{i=1}^r c(x_i),\qquad
 W=\sum_{m\ge0}\frac1{(m+1)^2}\int_{K_m}\prod_{i=1}^r c(x_i).
\end{equation*}
The summands have total degree~$m$ in~$\mathbf x$, and both series have constant term
one. Set~$h=n-k$ and~$d_h=(2h)!/(2^h h!)$.

\begin{prop}\label{p:class}
For~$n\ge k$ one has
\begin{equation}\label{e:class}
 \frac{C_{H_n}(c_{2\lambda})}{d_h}=[\mathbf x^\lambda]UW^h,\qquad
 \frac{(h+1)C_{K_n}(c_{2\lambda})}{(n+1)^2 d_h}
 =[\mathbf x^\lambda]W^{h+1}.
\end{equation}
As functions of~$h$, the two right-hand sides are polynomials of degree~$k$ with the
same leading coefficient~$6^k/\prod_i\lambda_i!$.
\end{prop}

\begin{proof}
Since the roots occur in opposite pairs, the identity for the total Chern class at
the end of Section~\ref{sec:kum} gives
\begin{equation*}
 \prod_{i=1}^r c(x_i)=\exp\left(\sum_{a\ge1} s_a\ch_{2a}\right),
 \qquad s_a=-(2a-1)!\sum_{i=1}^r x_i^a\,.
\end{equation*}
For the signed series~\eqref{e:HB} use~$t_a=(-1)^a s_a$. Thus~$\cH(z;t)=U(z\mathbf
x)$ and~$\cB(z;t)=zW(z\mathbf x)$, since each weight~$m$ acquires the sign~$(-1)^m$
twice.

Multiply~\eqref{e:fujgen} by~$t^d/d!$ with this substitution and sum over~$\sum a
d_a=k$. On the left the sign~$(-1)^k$ cancels the sign introduced by~$t^d=(-1)^k
s^d$. Taking~$[\mathbf x^\lambda]$ gives the desired Chern product with no symmetry
factor, since the variables are labelled. On the right the extraction in~$z$ is
automatic, as the powers of~$z$ are~$k+h$ and~$k+h+1$, respectively. This
proves~\eqref{e:class}.

Put~$T=W-1$. The right sides of~\eqref{e:class} are
\begin{equation}\label{e:binom}
 \sum_{j=0}^k\binom hj[\mathbf x^\lambda]UT^j,\qquad
 \sum_{j=0}^k\binom{h+1}j[\mathbf x^\lambda]T^j.
\end{equation}
Only~$j=k$ can contribute to the coefficient of~$h^k$. The linear part of~$T$
is~$6\sum_i x_i$, since~$\int_{K_1}c_2=24$. Thus the coefficient of~$\mathbf
x^\lambda$ in~$T^k$ is~$6^k k!/\prod_i\lambda_i!$. Both binomial polynomials at~$j=k$
have leading coefficient~$1/k!$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:reduce}]
Under the first condition every monomial of total degree at most~$d$ has positive
coefficient in both~$U$ and~$W$. Indeed, its exponents after deleting zeros specify a
product of even Chern classes in top degree. For~$k\le d$, taking~$\mathbf x^\lambda$
from~$U$ in the first extraction of~\eqref{e:class} and from any one copy of~$W$ in
the second gives a positive contribution. The remaining contributions are
nonnegative. Conversely, take~$n=k$. For arbitrary fixed~$\lambda$, eventual
positivity follows from the leading coefficient in Proposition~\ref{p:class}.

To verify the first condition for~$d=15$, use~$F_m,J_m$ from Section~\ref{sec:first}.
For each~$m$ and each family define a linear functional~$I_m$ on weight~$m$ monomials
by
\begin{equation*}
 I_m\left(\prod_a\ch_{2a}^{b_a}\right)=
 \left(\prod_a b_a!\right)\left[\prod_a t_a^{b_a}\right]\mathcal F_m,\qquad
 \mathcal F_m=F_m\ \text{or}\ J_m.
\end{equation*}
Initialize~$P_0=1$ and use Newton's recursion
\begin{equation}\label{e:newton}
 P_j=-\frac1{2j}\sum_{a=1}^j (2a)!\,\ch_{2a}P_{j-a}\qquad(1\le j\le15)
\end{equation}
to represent~$c_{2j}$. This follows by logarithmic differentiation of~$c(x)$. For
each nonincreasing list~$\lambda$ of sum~$m$ compute~$I_m(\prod_i P_{\lambda_i})$. In
both families the minimum at each~$m$ occurs at the single part~$(m)$. For example,
at~$m=15$ the two minima are~$563116739584$ and~$126976$, respectively. The one-part
values are positive by the Euler number formulas of Section~\ref{sec:kum}. The~$683$
partitions with~$1\le m\le15$ therefore give~$1366$ positive integers. This proves
the asserted bound.
\end{proof}

For the Kummer series alone the two positivity conditions are also equivalent, since
only~$W$ occurs in the second formula of~\eqref{e:class}. The first uses both series.
For a single Chern class the argument works in every degree without computation.
Indeed, for~$r=1$ the coefficients of~$U$ and~$W$ are the Euler numbers of the two
families with the indicated positive rescaling. Thus~$C_X(c_{2k})>0$ throughout both
series for all~$1\le k\le n$. This recovers the single-class positivity
in~\cite[Theorem 4.2, Proposition 4.3 and Remark 4.4]{COT}. For arbitrary products,
the same remark reports numerical checks through~$n=10$ using Song's software. In
Theorem~\ref{th:reduce} the bound is on~$k$, with no upper bound on~$n$.

\subsection{Inserting the fourth Chern class}
For the two series, introduce the differential operator and specialization
\begin{equation*}
 \mathcal D=\tfrac12\partial_{t_1}^2-6\partial_{t_2},\qquad
 t_*=(1,0,0,\ldots),\qquad H=\cH(z;t_*),\quad B=\cB(z;t_*).
\end{equation*}
All parameter derivatives of~$\cH,\cB$ are taken at fixed~$z$. The signs
in~\eqref{e:HB} convert the integrand at~$t_*$ into~$\exp(c_2)$ in top degree. The
operator~$\mathcal D$ inserts~$c_4$ because~$c_4=\ch_2^2/2-6\ch_4$.

\begin{lemma}\label{l:four}
Define~$q=z+O(z^2)$, $p$ and~$y$ by
\begin{equation}\label{e:y}
 z=q\ee^{-4q+2q^2},\qquad p=1-2q,\qquad y=q/p\,.
\end{equation}
Then
\begin{equation}\label{e:spec}
 H=\frac{\ee^{-4q+2q^2}}{p^{14}},\qquad B=y,\qquad
 (\mathcal D\cH)|_{t_*}=4Hq^2P(y),\qquad
 (\mathcal D\cB)|_{t_*}=4qy^2R(y),
\end{equation}
where
\begin{align*}
 P(y)&=81+1088y+6365y^2+18020y^3+27800y^4+22592y^5+7616y^6,\\
 R(y)&=3+58y+179y^2+264y^3+200y^4+64y^5.
\end{align*}
The last two series in~\eqref{e:spec} have strictly positive coefficients in all
degrees from~$2$ and~$3$, respectively.
\end{lemma}

\begin{proof}
Set~$t_1=1$, $t_2=s$ and~$t_i=0$ otherwise. First keep~$q$ independent and take~$N=2$
in~\eqref{e:fixed}. By~\eqref{e:m}, \eqref{e:blocks} and~\eqref{e:grec},
\begin{equation*}
 X=(2g_1+2sg_2,\,2+2sg_1,\,2s)^\trp,\quad
 g_1=q-\frac{q^2}2X_1-\frac{q^3}6X_2,\quad
 g_2|_{s=0}=\frac{q^2}4-\frac{q^3}3.
\end{equation*}
Put~$a=3q^2-\tfrac{16}3q^3+2q^4$. Substituting in~$u=m^\trp X$ and~$V=1-b^\trp X$ yields
\begin{align*}
 g_1&=q-q^2+s(q^4-\tfrac43q^3)+O(s^2),\\
 u&=4q-2q^2+sa+O(s^2),\qquad V=p+s(2q^3-3q^2)+O(s^2).
\end{align*}
In the first determinant of~\eqref{e:cycles} the zero row of~$J$ removes index zero,
after which the last row of~$A$ vanishes. In the second only the entry~$(1,1)$
of~$T_+$ survives. The determinants are
\begin{align*}
 \Delta_1&=\det\left(I-2
 \begin{pmatrix}q&q^2/2\\q^2/2&q^3/3\end{pmatrix}
 \begin{pmatrix}1&s\\s&0\end{pmatrix}\right)
 =p-2sq^2-\tfrac13s^2q^4,\\
 \Delta_2&=1+sq^2.
\end{align*}
By~\eqref{e:log} we have~$\cH=\ee^{-u}V^{-2}(\Delta_1\Delta_2)^{-12}$
with~$z=q\ee^{-u}$. At~$s=0$ this gives~\eqref{e:y} and the asserted formula for~$H$.
Also
\begin{equation}\label{e:Dy}
 D_z=\frac q{p^2}\partial_q,\qquad D_z q=q(1+2y)^2,\qquad
 D_z y=y(1+2y)^3\,,
\end{equation}
so~$B=D_z(q-q^2)=y$ by~\eqref{e:HB}.

Now let a dot denote~$\partial_s|_{s=0}$ at fixed~$z$. Differentiating~$z=q\ee^{-u}$
gives~$\dot q=aq/p^2$. Thus for a function of~$(q,s)$ we add~$aD_z$ of its
specialization to the partial derivative at fixed~$q$. This gives
\begin{align*}
 A_0&=D_z\log H=1-p^{-2}+28qp^{-3}=24y+108y^2+112y^3,\\
 B_0&=\dot{\cH}/H=(A_0-1)a+(30q^2-4q^3)/p-12q^2\\
 &=\tfrac53 q^2(9+80y+110y^2+56y^3),\\
 \dot G_1&=q^4-\tfrac43 q^3+ay=\tfrac53 q^3(1-q)/p,\qquad
 \dot{\cB}=D_z\dot G_1\,.
\end{align*}
By weight, $\partial_{t_1}^2$ at~$t_*$ multiplies the contribution in
half-dimension~$m$ by~$m(m-1)$. Thus
\begin{align*}
 (\mathcal D\cH)|_{t_*}&=H\big(\tfrac12(D_z A_0+A_0^2-A_0)-6B_0\big),\\
 (\mathcal D\cB)|_{t_*}&=\tfrac12(D_z-1)(D_z-2)y-10D_z\big(q^3(1-q)/p\big).
\end{align*}
Substituting~$q=y/(1+2y)$ and~$D_z=y(1+2y)^3\partial_y$ gives the polynomials
in~\eqref{e:spec}. For instance, the last derivative is~$y^3(3+4y+2y^2)/(1+2y)$.

Since~$y=z+O(z^2)$, the relation~$(D_z-1)y=6y^2+12y^3+8y^4$ proves strict positivity
of every positive-degree coefficient of~$y$ by induction. The same holds for~$q$
by~\eqref{e:Dy}, and~$D_zH=A_0H$ with~$H(0)=1$ gives positivity for~$H$. The constant
terms of~$P$ and~$R$ are positive and all their coefficients are nonnegative. This
proves the last assertion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:fuj}]
It remains to prove the assertion for~$c_4c_2^{k-2}$ on the two series. Set~$h=n-k$.
By~\eqref{e:fujgen} and the identity for~$c_4$,
\begin{align*}
 C_{H_n}(c_4c_2^{k-2})&=\frac{(2h)!(k-2)!}{2^h h!}
 [z^n]\left.\mathcal D(\cH\cB^h)\right|_{t_*},\\
 C_{K_n}(c_4c_2^{k-2})&=\frac{(2h)!(k-2)!(n+1)^2}{2^h(h+1)!}
 [z^{n+1}]\left.\mathcal D(\cB^{h+1})\right|_{t_*}.
\end{align*}
Indeed, the specified coefficient of~$z$ has weight~$k$, so after differentiating
there remain exactly~$k-2$ copies of~$t_1$ in each surviving term. The sign~$(-1)^k$
cancels~$(-1)^{k-2}$ from~$\ch_2^{k-2}$. The product rule is
\begin{equation*}
 \mathcal D(fg)=(\mathcal D f)g+f(\mathcal Dg)
 +(\partial_{t_1}f)(\partial_{t_1}g).
\end{equation*}
All terms after expansion and specialization are nonnegative by Lemma~\ref{l:four}
and coefficientwise positivity of~$\cH,\cB$. In the first formula take~$z^k$
from~$(\mathcal D\cH)|_{t_*}$ and in the second take~$z^{k+1}$ from~$(\mathcal
D\cB)|_{t_*}$. The remaining~$h$ factors of~$B$ each supply~$z$. Both contributions
are strictly positive.
\end{proof}

\subsection{A comparison of normalized Fujiki constants}
For a partition~$\lambda\vdash k$ with~$1\le k\le n$ put
\begin{equation*}
 R_X(\lambda)=\frac{C_X(c_{2\lambda})}{C_X(1)},\qquad
 b_\lambda=\binom{k}{2}+\sum_i\binom{\lambda_i}{2}.
\end{equation*}

\begin{cor}\label{c:compare}
Let~$n\ge\max\{2,k\}$. The inequality
\begin{equation}\label{e:comparison}
 R_{H_n}(\lambda)\ \ge\ \left(1+\frac{2k}{n+1}\right)R_{K_n}(\lambda)>0
\end{equation}
holds for all partitions of weight~$k\le15$, and in every weight for~$(k)$, $(1^k)$
and~$(2,1^{k-2})$, the last for~$k\ge2$. For each fixed partition of arbitrary weight
it holds for all sufficiently large~$n$. In these ranges equality on the left occurs
exactly when~$k=1$.

For every fixed~$\lambda$ one has
\begin{align}
 \lim_{n\to\infty}R_{H_n}(\lambda)
 &=\lim_{n\to\infty}R_{K_n}(\lambda)=\frac{3^k}{\prod_i\lambda_i!},\label{e:complimit}\\
 \frac{R_{H_n}(\lambda)}{R_{K_n}(\lambda)}
 &=1+\frac{2k}{n+1}+\frac{20b_\lambda}{3n^2}+O_\lambda(n^{-3}).\label{e:compratio}
\end{align}
\end{cor}
For each fixed~$\lambda$, the largest~$a$ for which a lower bound with
factor~$1+a/(n+1)$ can hold for all sufficiently large~$n$ is therefore~$2k$. The
term involving~$b_\lambda$ distinguishes~$(k)$ from~$(1^k)$ for~$k\ge2$. The
restriction~$n\ge2$ matters since~$H_1$ and~$K_1$ are K3 surfaces and both normalized
values for~$(1)$ equal~$24$.

\begin{proof}
Keep the notation of Section~\ref{sec:reduction}. By~\eqref{e:fujgen} with no
insertions, $C_{H_n}(1)=d_n$ and~$C_{K_n}(1)=(n+1)d_n$. Put~$E=\sum_i
x_i\partial_{x_i}$ and~$\Delta=U-W-3EW$. Since~$E(W^{h+1})=(h+1)W^h EW$
and~$n+1+2k=h+1+3k$, equation~\eqref{e:class} gives
\begin{equation}\label{e:gap}
 R_{H_n}(\lambda)-\left(1+\frac{2k}{n+1}\right)R_{K_n}(\lambda)
 =\frac{d_h}{d_n}[\mathbf x^\lambda]\Delta W^h.
\end{equation}
A monomial whose nonzero exponents form~$\mu\vdash m$ has coefficient in~$\Delta$ given by
\begin{equation}\label{e:delta}
 \delta_\mu=\int_{H_m}c_{2\mu}-\frac{3m+1}{(m+1)^2}\int_{K_m}c_{2\mu}.
\end{equation}

\smallskip
\noindent\emph{Fixed partition.}
The constant and linear terms of~$\Delta$ vanish. In weight two we
have~$324-7\cdot108/9=828-7\cdot756/9=240$. Thus, writing the linear part of~$W$
as~$W_1$ and the quadratic part of~$\Delta$ as~$\Delta^{(2)}$,
\begin{equation*}
 W_1=6\sum_i x_i,\qquad
 \Delta^{(2)}=240\left(\sum_i x_i^2+\sum_{i<j}x_ix_j\right).
\end{equation*}
For~$k=1$ the difference in~\eqref{e:gap} vanishes. For~$k\ge2$ the
polynomial~$[\mathbf x^\lambda]\Delta W^h$ has degree~$k-2$ in~$h$, with leading
coefficient
\begin{equation*}
 [\mathbf x^\lambda]\frac{\Delta^{(2)} W_1^{k-2}}{(k-2)!}
 =\frac{240\cdot6^{k-2}}{\prod_i\lambda_i!}
 \left(\sum_i\lambda_i(\lambda_i-1)+\sum_{i<j}\lambda_i\lambda_j\right)
 =\frac{240\cdot6^{k-2}b_\lambda}{\prod_i\lambda_i!}.
\end{equation*}
Indeed, only the choice of~$k-2$ linear terms in~$W^h$ can contribute to that degree.
By Proposition~\ref{p:class}, both normalized values
equal~$3^k/\prod_i\lambda_i!+O_\lambda(n^{-1})$,
since~$d_h/d_n=(2n)^{-k}(1+O_\lambda(n^{-1}))$ and~$(n+1)/(h+1)=1+O_\lambda(n^{-1})$.
Dividing~\eqref{e:gap} by~$R_{K_n}(\lambda)$ gives~\eqref{e:compratio}, proving
eventual strictness for~$k\ge2$.

\smallskip
\noindent\emph{All admissible dimensions.}
Suppose~$k\le15$ or~$\lambda$ belongs to one of the three families in the statement.
Every nonconstant monomial dividing~$\mathbf x^\lambda$ again satisfies one of these
conditions after zero exponents are dropped. Its coefficient in~$W$ is positive by
Theorems~\ref{th:fuj} and~\ref{th:reduce} and the single-class calculation in
Section~\ref{sec:reduction}. It suffices to prove~$\delta_\mu>0$ under the same
conditions for~$m\ge2$. Indeed, for~$k\ge2$ taking the constant term of~$W^h$
in~\eqref{e:gap} then gives a strictly positive contribution.

For~$2\le m\le15$, subtracting the two values from~\eqref{e:newton} with the
multiplier in~\eqref{e:delta} gives~$682$ positive differences. More explicitly, the
minimum at each weight is attained at~$(m)$, with a tie at~$m=2$. For a single part
in any weight, the Euler formulas in Section~\ref{sec:kum} give
\begin{equation*}
 \delta_{(m)}\ge\binom{m+23}{23}-\frac{(3m+1)(m+1)^2(m+2)}{2}.
\end{equation*}
Here we kept the first factor of the Hilbert product and bounded the divisor sum
by~$1+\cdots+(m+1)$. The two terms agree at~$m=1$. The first grows faster at each
step, since comparison of their successive ratios reduces to
$(m+24)(3m+1)(m+1)-(3m+4)(m+2)(m+3)=m(57m+59)>0$.

For powers of~$c_2$ use Lemma~\ref{l:four}. Write~$D=D_z$, $s=p^{-1}=1+2y$, $F=y/z$
and~$\rho=H/F$. Since~$Dy=ys^3$,
\begin{equation*}
 \sum_{m\ge1}\delta_{(1^m)}\frac{z^m}{m!}
 =H-(1+3D)F=Fs^3(\ee^A-3+2p^3),\qquad
 A=-10\log p-8q+4q^2.
\end{equation*}
Indeed~$\rho=s^3\ee^A$. As a series in~$q$, $A$ starts with~$12q$ and has nonnegative
coefficients. In the parentheses the constant and linear terms cancel. The quadratic
coefficient is positive, and~$12^3/6>16$ dominates the negative cubic coefficient
of~$2p^3$ in absolute value. Higher coefficients are positive. Substitution of~$q(z)$
preserves these signs by~\eqref{e:Dy}.

Finally, by~\eqref{e:spec} the two series for one insertion of~$c_4$ are~$4Hq^2P(y)$
and~$4Fq^2sR(y)$, where the Kummer series has been divided by~$z$. Applying~$1+3D$ to
the latter and using~$Dq=qs^2$ gives
\begin{align*}
 \sum_{m\ge2}\delta_{(2,1^{m-2})}\frac{z^m}{(m-2)!}
 &=4Fq^2\big((\rho-s^3)P+s^3 L+2sR\big),\\
 L&=P-3\big((3+4y)R+ysR'\big),
\end{align*}
where the polynomials are evaluated at~$y$ and~$R'=\dd R/\dd y$. In ascending order
the coefficients of~$L$ are
\begin{equation*}
 54,\quad356,\quad2636,\quad8972,\quad15680,\quad13856,\quad4928.
\end{equation*}
Since~$\rho-s^3=s^3(\ee^A-1)$ has nonnegative coefficients, the last series of
differences is strictly positive in every degree from two onwards.
\end{proof}

\section{Rozansky--Witten invariants of necklace graphs}\label{sec:rw}
\subsection{Connected closures of two-wheels}
For a fixed irreducible holomorphic symplectic manifold~$X$ of dimension~$2n$, choose
a hyperk\"ahler metric and scale the symplectic form~$\sigma$ so that~$q_X(\alpha)=2$
for~$\alpha=\sigma+\bar\sigma$. Put
\begin{equation}\label{e:volume}
 V_X=\frac1{n!}\int_X\sigma^n\bar\sigma^n
 =n!\int_X\ee^\alpha=\frac{2^n n!}{(2n)!}C_X(1).
\end{equation}
The middle equality follows by type. Following~\cite[\S2]{Saw}, lower the tangent
index of the curvature tensor with~$\sigma$ to
obtain~$\Psi\in\Omega^{0,1}(X,\operatorname{Sym}^3\Omega_X^1)$. For an oriented
trivalent graph~$\Gamma$ on~$2j$ vertices, contract a copy of~$\Psi$ at each vertex
with the inverse form along the edges and alternate the antiholomorphic indices.
Write
\begin{equation*}
 \mathcal R_\Gamma=\frac{[\Gamma(\Psi)]}{(8\pi^2)^j}
 =\gamma_\Gamma[\bar\sigma]^j\in H^{0,2j}(X),\qquad j\le n.
\end{equation*}
The scalar exists since this space is one-dimensional. It is Sawon's coefficient
divided by~$(8\pi^2)^j$. Disjoint union multiplies these scalars in total degree at
most~$2n$, and in top degree~$b_\Gamma(X)=V_X\gamma_\Gamma$. In particular
\begin{equation}\label{e:topgraph}
 b_{\Theta^{n-k}\Theta_k}(X)=V_X\gamma_\Theta^{\,n-k}\gamma_{\Theta_k}\,.
\end{equation}

The powers of~$c_2$ determine the connected graphs in~\eqref{e:topgraph}. With a
single variable~$t$, put
\begin{equation}\label{e:mom}
 M_X(t)=\sum_{j=0}^n\frac{(n-j)!}{j!\,V_X}
 \left(\int_X c_2^j\ee^\alpha\right)t^j\,.
\end{equation}
Its constant term is one. In the rest of this section identities involving~$M_X(t)$
or its logarithm are taken modulo~$t^{n+1}$.

\begin{lemma}\label{l:moment}
In the planar orientation of Theorem~\ref{th:rw},
\begin{equation}\label{e:necklog}
 \log M_X(t)=\sum_{j=1}^n\frac{\gamma_{\Theta_j}}{2j}t^j.
\end{equation}
\end{lemma}

\begin{proof}
Let~$w_2$ be the planar two-wheel, with two rim edges and two outward spokes.
Let~$P_j$ be the sum of its closures on~$j$ labelled copies, one term for each
perfect matching of the~$2j$ distinct legs, and set~$P_0=1$. Extend~$\mathcal R$
and~$\gamma$ linearly. We use the wheel contraction of~\cite[\S2.2, Proposition
5]{SawTh} in the form
\begin{equation}\label{e:wheel}
 \mathcal R_{P_j}\frac{\sigma^n}{n!}=(2c_2)^j\frac{\sigma^{n-j}}{(n-j)!}.
\end{equation}
Here the second Newton sum is~$2!\ch_2=-2c_2$, and the planar orientations supply a
sign~$(-1)^j$. In particular we use~$w_2$ throughout, whereas~$\widetilde w_2=-w_2$
in~\cite{NieRW}.

We give the reduction to the top-degree contraction to fix the factorials for~$j<n$.
Keep the curvature traces over the entire tangent space. The alternating contraction
of the~$2j$ remaining holomorphic slots with inverse forms sums over matchings, each
counted~$2^jj!$ times in the full permutation sum. Write~$\sigma=\sum_{i=1}^n E_i$ in
a symplectic coframe, with~$E_i$ the exterior product of the two members of the~$i$th
pair. On an exterior basis monomial in the free slots, both the contraction and
multiplication by~$\sigma^{n-j}$ vanish unless it consists of~$j$ complete pairs. For
a product~$E_{i_1}\cdots E_{i_j}$ the contraction is precisely the top-degree
contraction on those slots, and
\begin{equation*}
 E_{i_1}\cdots E_{i_j}\frac{\sigma^{n-j}}{(n-j)!}=\frac{\sigma^n}{n!}.
\end{equation*}
This proves~\eqref{e:wheel}. Multiplying by~$\bar\sigma^{n-j}/(n-j)!$ and integrating
gives
\begin{equation*}
 \gamma_{P_j}=\frac{2^j(n-j)!}{V_X}\int_X c_2^j\ee^\alpha\,.
\end{equation*}

For~$1\le j\le n$ this integrated identity also follows in the conventions of
Nieper-Wi{\ss}kirchen from~\cite[Proposition 18, (77), (80)--(82)]{NieRW} with the
partition~$(1^j)$. Indeed, the closure of~$\widetilde w_2^j$ is~$(-1)^jP_j$ and the
Newton sum there is~$s_2=2!\ch_2=-2c_2$, so the signs cancel. The factor~$(n-j)!/V_X$
comes from~\eqref{e:volume}.

In a connected matching, shrinking each wheel to a point gives a cycle. For~$j\ge3$
there are~$(j-1)!/2$ unoriented cycles and~$2^j$ ways to assign the two legs at each
wheel to its neighbours. There are two connected matchings for~$j=2$ and one
for~$j=1$. All yield the same oriented necklace~$\Theta_j$. Indeed, arrange the
wheels in cycle order with their rim edges as the two arcs of each bead.
Interchanging the two legs is a half-turn of the bead in the plane and preserves the
cyclic orders. For two beads the two joining arcs run on opposite sides, and for a
single bead we get the planar theta. Thus the sum over connected matchings
is~$2^{j-1}(j-1)!\Theta_j$, with no automorphism divisor.

Now~$M_X=\sum_j\gamma_{P_j}(t/2)^j/j!$. Grouping matchings by the set partition of
the wheels into connected components and using multiplicativity
gives~\eqref{e:necklog}, as in~\cite[(37)--(40)]{NieRW}.
\end{proof}

\subsection{Evaluation by series inversion}
Nieper-Wi{\ss}kirchen proved affine dependence on the length for the normalized
connected polywheels of the two series~\cite[Theorem 3]{NieRW}. The common slope also
explains the common limit in~\eqref{e:complimit}. For~$n\ge2$ the lengths are~$n$
and~$n+1$, respectively, and the induced forms have our normalization
by~\cite[(61)--(62)]{NieRW} and~\eqref{e:volume}. For~$\mu\vdash k\le n$ the scalar
in Nieper-Wi{\ss}kirchen's convention for the closure of~$\prod_i\widetilde
w_{2\mu_i}$ is
\begin{equation*}
 \frac{d_n}{d_{n-k}}\frac{C_X(\prod_i s_{2\mu_i})}{C_X(1)},\qquad
 s_{2a}=(2a)!\ch_{2a},
\end{equation*}
by~\eqref{e:volume} and~\cite[Proposition 18, (77), (80)--(82)]{NieRW}. Grouping by
connected components as in~\cite[Proposition 6]{NieRW} gives products of at
most~$\ell(\mu)$ affine factors. In the Newton expansion of~$c_{2\lambda}$ only the
term~$c_2^k/\prod_i\lambda_i!$ with all two-wheels closed separately can therefore
contribute in degree~$k$ in~$n$. For necklaces we can evaluate both coefficients of
the affine function explicitly.

\begin{proof}[Proof of Theorem~\ref{th:rw}]
By~\eqref{e:volume} and~\eqref{e:fujgen} with~$k=0$, we have~$V_{H_n}=1$ for~$n\ge1$
and~$V_{K_n}=n+1$ for~$n\ge2$. We treat~$K_1$ separately. Put~$N=n+1$.
By~\eqref{e:defFu},
\begin{equation}\label{e:momFu}
 [t^j]M_X(t)=\frac{(n-j)!}{j!\,V_X}
 \frac{2^{n-j} C_X(c_2^j)}{(2n-2j)!}.
\end{equation}
Using~$c_2=-\ch_2$ in~\eqref{e:fujgen} and the specialization~\eqref{e:spec} yields
\begin{equation*}
 [t^j]M_{H_n}=[z^n]H(z)B(z)^{n-j},\qquad
 [t^j]M_{K_n}=\frac{N}{N-j}[z^N]B(z)^{N-j}.
\end{equation*}
In fact the specified power of~$z$ forces weight~$j$, so only the term with~$t_1^j$
survives the specialization.

Let~$\tau$ be the compositional inverse of~$B$ and put~$F(t)=t/\tau(t)$.
Substituting~$z=\tau(t)$ in the two coefficient residues gives
\begin{equation*}
 M_{H_n}(t)=H(\tau(t))F(t)^n\frac{t\tau'(t)}{\tau(t)},\qquad
 M_{K_n}(t)=F(t)^N.
\end{equation*}
For the second identity, integration by parts gives
\begin{equation*}
 \operatorname*{Res}_{t=0}t^{N-j}\tau'(t)\tau(t)^{-N-1}\dd t
 =\frac{N-j}{N}[t^j]F(t)^N.
\end{equation*}
Put~$u=t/(1+2t)$ and~$P=4u-2u^2$. By~\eqref{e:y} and~\eqref{e:spec},
\begin{equation*}
 \tau=u\ee^{-P},\qquad F=(1+2t)\ee^P,\qquad
 t\tau'/\tau=(1+2t)^{-3},\qquad H(\tau)=(1+2t)^{14}\ee^{-P}.
\end{equation*}
It follows that
\begin{align*}
 \log M_{H_n}&=(n+11)\log(1+2t)+(n-1)P,\\
 \log M_{K_n}&=(n+1)\big(\log(1+2t)+P\big).
\end{align*}
Now~$2k[t^k]P=(-1)^{k-1}2^k k(k+3)$ and~$2k[t^k]\log(1+2t)=(-1)^{k-1}2^{k+1}$. In
particular~\eqref{e:necklog} gives~$\gamma_\Theta=12(n+3)$ and~$12(n+1)$,
respectively. Substitution in~\eqref{e:topgraph} proves both evaluations. For~$K_1$,
a K3 surface, the first formula at~$n=k=1$ gives~$48$, as does the second.
Equations~\eqref{e:volume}, \eqref{e:necklog} and~\eqref{e:momFu} express these
invariants in terms of deformation-invariant constants.

Finally suppose~$c_2=a q_X^\vee$ with~$a>0$. By~\eqref{e:dual} and~\eqref{e:momFu},
the ratio of the coefficient of~$t^j$ to the preceding one is~$a(b+2n-2j)/j$,
where~$b=b_2(X)$. Thus
\begin{equation*}
 M_X(t)=(1+2at)^{b/2+n-1},\qquad
 \gamma_{\Theta_k}=(-1)^{k-1}(b+2n-2)(2a)^k.
\end{equation*}
By~\eqref{e:topgraph} the signed invariant is~$V_X(2a)^n(b+2n-2)^{n-k+1}>0$. In
particular~$(n,b,a,V_X)$ equals~$(3,8,2,4)$ for~$\mathrm{OG6}$ and~$(5,24,3/2,1)$
for~$\mathrm{OG10}$ by~\cite[\S\S4.2--4.3]{BS}.
\end{proof}

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
The author thanks Professor Kefeng Liu for his guidance and support as an advisor.

\medskip
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check
proofs, verify calculations, and draft and revise the manuscript. The author takes
full responsibility for the content of this paper.

\begingroup
\linespread{1.00}
\endgroup

\medskip
\noindent\begin{minipage}{\textwidth}
\small\raggedright
\textbf{Yexu Xing}\\
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai,
China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par

\end{document}